\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{%
  \usepackage{txfonts}%
  \typeout{C147 FONT NOTE: Times-compatible TX fallback; NewTX unavailable.}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\graphicspath{{figures/}}
\hypersetup{pdftitle={Vector dissipation with exact material return: a fixed-flow construction and terminal channels},pdfauthor={Mark Gladden},pdfsubject={C147 / D50D-XH008-04, research manuscript}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\HH}{\mathcal H}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\DeclareMathOperator{\ran}{ran}

\title{Vector dissipation with exact material return:\\a fixed-flow construction and terminal channels}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We construct a prescribed incompressible drift on the two-torus that returns every material particle exactly and every fixed passive scalar strongly in the zero-diffusivity limit, while completely dissipating a selected infinite-dimensional space of divergence-free passive vectors. The vector equation has a pressure constraint and no stretching term. The drift is independent of viscosity, is smooth in time with values in every spatial H\"older class below Lipschitz, and has unique material trajectories. The dissipative space is closed, has a smooth orthonormal basis, and is obtained by correcting the initial data before taking the viscosity limit. Each fixed finite corrected core has a quantitative terminal decay bound. The construction combines closed material loops, pressure-induced Fourier transfer, full-space control of approximation errors, and shrinking diffusion intervals. A separate endpoint theorem identifies an infinite-dimensional conservative channel and rules out universal vector loss in the stated smooth-prefix class. Repeating the same block realizes any summable sequence of cycle energy losses through a fixed $L^2$ datum. The analytic proofs, a finite exact-arithmetic example, and the explicitly limited Lean verification are provided separately.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize The verification scope and substantive use of AI are specified in Section~\ref{sec:verification} and Appendix~\ref{app:formal}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
An incompressible flow can move particles around closed paths and return their labels exactly. Inviscid scalar transport then returns every scalar. A divergence-free vector transported componentwise and continually projected onto the divergence-free subspace need not return: the pressure constraint retains information about the intervening path. We use this difference to produce complete terminal vector dissipation on a closed infinite-dimensional space under a drift for which scalar dissipation vanishes.

The equation is an established model for isolating pressure from the nonlinear feedback of fluid dynamics. Kumar studies its dissipative version in a Couette input/output setting, constructing viscosity-dependent flows with logarithmically vanishing dissipation~\cite{Kumar2024}. Kumar and Weber study mixing and small-scale formation for the inviscid equation under a uniform $W^{1,q}$ constraint~\cite{KumarWeber2026}. Here the domain is periodic, the observation time is finite, and the drift is selected once, before viscosity. Its increasingly fine controls are not subject to their uniform Sobolev budget. These differences of geometry, quantifiers and control budget preclude a direct comparison of dissipation rates.

The distinction from scalar transport has a precise precedent. Drivas and Eyink derive a scalar fluctuation--dissipation relation and explain why a potentially singular pressure contribution obstructs its direct extension to a criterion based only on particle positions for vector energy loss~\cite[Sec.~5, Eq.~(5.6)]{DrivasEyink2017}. The nonstretching, pressure-bearing model also appears in earlier stochastic passive-vector work~\cite{AradProcaccia2001,Adzhemyan2001}. The present prescribed deterministic drift gives a concrete setting in which material return, scalar return and vector energy loss can be compared under the same evolution. It does not give a self-consistent Navier--Stokes construction.

Rough-drift anomalous dissipation and the regularity class alone are not the distinguishing features. Elgindi and Liss construct scalar anomalous dissipation with a drift smooth in time into every spatial $C^\alpha$, $\alpha<1$~\cite{ElgindiLiss2024}. Hess-Childs and Rowan obtain universal total scalar dissipation with explicit quantitative bounds~\cite{HessChildsRowan2025}. Our scalar and vector outcomes go in opposite directions under one drift. The vector data quantifier is also different: complete loss holds on a constructed closed range, while arbitrarily small residuals on a prescribed compact family require a family- and tolerance-dependent drift. Neither statement is universal vector dissipation.

The local mechanism is geometric. A closed path of volume-preserving maps induces a closed path of divergence constraints; parallel transport along those constraints can rotate vector data even when the material map returns to identity. Arnold's hydrodynamic geometry and later curvature calculations provide the broader setting~\cite{Arnold1966,Khesin2013}; projection transport and commutator product formulas are established tools~\cite{Avron2012,ChildsWiebe2013}. Related smooth projection dependence appears in diffeomorphism geometry~\cite{Martin2026}. The work needed here is specific: isolate Fourier transfers while protecting every incident boundary edge, realize them by actual closed words on the full Sobolev space, and absorb their errors into one fixed initial-data correction.

The paper follows those dependencies. Section~\ref{sec:model} states the scalar/vector result and its data quantifiers. Section~\ref{sec:loops} explains the closed-loop transfer; Section~\ref{sec:construction} explains how its approximate finite stages yield exact limiting loss. Section~\ref{sec:terminal} proves a structural restriction: terminal adjoints converge to an isometry, whose range is a conservative channel. Section~\ref{sec:profiles} applies its classical shift structure~\cite{Sarkar2014} to cycle losses. The explicit finite example in Section~\ref{sec:finite} illustrates the local construction. Appendices~\ref{app:fourier}--\ref{app:finite} contain the analytic proofs, and Appendix~\ref{app:formal} records the separate formal-verification scope.

\section{Model and main result}\label{sec:model}
Equip $\T^2=(\R/2\pi\Z)^2$ with normalized measure. Set
\[
\HH=L^2_{\mathrm{div},0}(\T^2;\R^2),
\]
the real Hilbert space of mean-zero, divergence-free vector fields. The Leray projection $\mathbb P$ includes constants, so its Fourier symbol at zero is the identity; put $\mathbb P^{\perp}=I-\mathbb P$. The prescribed divergence-free drift $U$ transports vectors and scalars by
\begin{align}
\partial_t v_\nu+\mathbb P(U\cdot\nabla v_\nu)&=\nu\Delta v_\nu,
&v_\nu(0)&=f,\label{eq:model-vector}\\
\partial_t\theta_\nu+U\cdot\nabla\theta_\nu&=\nu\Delta\theta_\nu,
&\theta_\nu(0)&=\theta_0.\label{eq:model-scalar}
\end{align}
Equivalently, the vector equation contains a mean-zero pressure $\pi_\nu$:
\begin{equation}\label{eq:pressure-form}
\begin{aligned}
\partial_t v_\nu+U\cdot\nabla v_\nu+\nabla\pi_\nu&=\nu\Delta v_\nu,\\
\Delta\pi_\nu&=-\operatorname{div}(U\cdot\nabla v_\nu).
\end{aligned}
\end{equation}
For a smooth inviscid solution on a finite smooth interval, $\frac{d}{dt}v(t,X(t,x))=-\nabla\pi(t,X(t,x))$ along a material trajectory, whereas a scalar is constant there. Thus particle return does not force vector return. Pressure contributes no net work to the $L^2$ energy identity, but it changes which vector field the diffusion subsequently acts on.

There is no stretching term. In particular, \eqref{eq:model-vector} is not the linearized Euler equation, the magnetic induction equation, or an assertion that $U=v_\nu$. For bounded $U$ and $\nu>0$, the variational solution is unique and satisfies
\begin{equation}\label{eq:energy}
\frac12\norm{v_\nu(t)}_2^2+
\nu\int_0^t\norm{\nabla v_\nu(s)}_2^2\dd s
=\frac12\norm f_2^2.
\end{equation}
The scalar identity is analogous. On every finite smooth interval, inviscid vector propagation is unitary. We write $S_\nu(t,s)$ for vector propagation and use $F_\nu=S_\nu(T,0)$ for a complete block.

For a finite set of nonzero Fourier labels, include both real phases of the normalized divergence-free modes. Their span is called a finite Fourier core. The construction may be chosen close to the identity on a prescribed core, as follows.

\begin{theorem}[Scalar return and selected vector loss]\label{thm:construction}
Given a finite Fourier core $E_0\subset\HH$ and $0<\eta<1$, there are $T<\infty$, one viscosity-independent divergence-free drift $U$, and an isometry $\mathcal Q:\HH\to\HH$ with closed range $\mathcal G$ such that:
\begin{enumerate}
\item $U=0$ at and after $T$, is spatially smooth on every compact subinterval of $[0,T)$, and belongs to
\[
\bigcap_{0\le\alpha<1}C^\infty([0,\infty);C^\alpha(\T^2)).
\]
Every material trajectory is unique forward and backward, including through $T$. The time-$T$ parcel map is the identity.
\item For every fixed $\theta_0\in L^2(\T^2)$, the solution of \eqref{eq:model-scalar} satisfies $\theta_\nu(T)\to\theta_0$ strongly in $L^2$. Its integrated diffusivity dissipation tends to zero.
\item The images under $\mathcal Q$ of the real Fourier basis are smooth and form an orthonormal basis of the infinite-dimensional space $\mathcal G$. For every fixed $g\in\mathcal G$,
\begin{equation}\label{eq:main-loss}
F_\nu g\longrightarrow0\quad\text{strongly in }\HH.
\end{equation}
The dissipation measures on $[0,T]$ converge weakly to $\frac12\norm g_2^2\delta_T$.
\item The prescribed core satisfies
\begin{equation}\label{eq:nearidentity}
\norm{(\mathcal Q-I)|_{E_0}}_{2\to2}\le\eta.
\end{equation}
For every fixed finite Fourier core $E_R$, there are $C_R,\nu_R>0$ and $c>0$ such that, for $f\in E_R$ and $0<\nu<\nu_R$,
\begin{equation}\label{eq:main-rate}
\begin{aligned}
\norm{F_\nu\mathcal Q f}_2
&\le C_R e^{-c L_\nu/\log(e+L_\nu)}\norm f_2,\\
L_\nu&=\log(e/\nu).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

The constants and activation thresholds in this construction are not numerically quantified here. The rate is a bound on each fixed finite corrected core, not on the whole unit sphere of $\mathcal G$. If $P_R$ denotes projection onto an increasing family of finite Fourier cores, contraction gives the useful full-space estimate
\begin{align}
\norm{F_\nu\mathcal Q f}_2
&\le\norm{(I-P_R)f}_2\nonumber\\
&\quad+C_R e^{-cL_\nu/\log(e+L_\nu)}\norm{P_Rf}_2.
\label{eq:data-tail}
\end{align}
The closed range $\mathcal G$ need not consist of smooth vectors; its finite basis span does. The isometry $\mathcal Q$ is not asserted to be onto. Uniqueness of trajectories is a special consequence of exact closure at every stage endpoint and vanishing excursions, proved in Appendix~\ref{app:continuum-timing}; it does not follow from the H\"older class alone.

\begin{corollary}[Prescribed compact data]\label{cor:compact}
For every compact $K\subset\HH$ and $\varepsilon>0$, there is one drift with the scalar and parcel properties of Theorem~\ref{thm:construction} for which
\begin{equation}\label{eq:compact}
\limsup_{\nu\downarrow0}\sup_{f\in K}\norm{F_\nu f}_2\le\varepsilon.
\end{equation}
The drift may depend on $K$ and $\varepsilon$, but not on viscosity.
\end{corollary}
\begin{proof}
Finite Fourier projections approximate a compact set uniformly. Put $M=\sup_{f\in K}\norm f_2$ and choose a core $E_0$ with uniform tail less than $\varepsilon/3$. Choose $\eta\le\varepsilon/[3(M+1)]$. For $p=P_{E_0}f$, contraction, \eqref{eq:nearidentity}, and \eqref{eq:main-rate} give
\[
\norm{F_\nu f}_2\le\norm{f-p}_2+
\bigl(\eta+C_{E_0}e^{-cL_\nu/\log(e+L_\nu)}\bigr)M.
\]
Taking the supremum and then the limsup proves the claim.
\end{proof}
This corollary concerns the originally prescribed data, without replacing them by corrected data. It does not permit setting $\varepsilon=0$ after the drift has been selected.

\begin{table}[tb]
\centering\small
\begin{tabularx}{\columnwidth}{@{}lX@{}}
\toprule
Symbol & Role \\
\midrule
$J_n$ & Isometric Fourier dilation, $p\mapsto2^np$.\\
$V_n,\ \mathcal T_n$ & Actual inviscid stage and its accumulated prefix.\\
$\mathcal Q$ & Fixed correction of the initial data; $\mathcal G=\ran\mathcal Q$.\\
$F_\nu$ & Viscous propagation over one complete block.\\
$B$ & Terminal adjoint isometry; $\mathcal C=\ran B$.\\
$\mathcal D,\ \mathcal N$ & Complete-loss space and weak-loss space $\ker B^*$.\\
\bottomrule
\end{tabularx}
\caption{The two isometries have different roles: $\mathcal Q$ prepares dissipative data, while $B$ prepares inputs recovered after one block.}\label{tab:notation}
\end{table}

\section{Closed material loops and Fourier transfer}\label{sec:loops}
\subsection{Where the vector response survives}
For a smooth divergence-free field $V$, write $L_V=V\cdot\nabla$. Let $F_a$ and $G_b$ be the flows of $V$ and $W$. Traversing the rectangle in the family $F_a\circ G_b$ gives the chronological control word
\begin{equation}\label{eq:rectangle}
V,\quad(F_\epsilon)_*W,\quad -V,\quad-W,
\end{equation}
each segment with positive action $\epsilon$. Its material endpoint is exactly the identity. For vectors, the leading endpoint change is
\begin{align}
K(V,W)
&=\mathbb P L_{[V,W]}-[\mathbb P L_V,\mathbb P L_W]\nonumber\\
&=\mathbb P L_V\mathbb P^{\perp}L_W-\mathbb P L_W\mathbb P^{\perp}L_V.
\label{eq:curvature}
\end{align}
This bounded skew-adjoint curvature vanishes for translations. Fully retracing a control word also cancels its inviscid vector response. The rectangle \eqref{eq:rectangle} is a closed material loop with a nontrivial path in the family of divergence constraints, rather than simple reversal.

The bounded-operator formulation is important. If $C_g f=f\circ g$ acts componentwise along a volume-preserving material path and $R_g=C_g\mathbb PC_g^{-1}$, then the moving-frame vector solves
\begin{equation}\label{eq:projection-ode}
\dot w=[\dot R_g,R_g]w,\qquad R_gw=w.
\end{equation}
Equation~\eqref{eq:projection-ode} is the standard projection-transport equation~\cite{Avron2012}. At a closed material endpoint $C_g=I$, so there is no final pullback that would introduce an unbounded transport derivative. The scaled elliptic proof in Appendix~\ref{app:continuum} gives operator-norm smoothness on fixed Sobolev spaces, including frequencies outside the carrier sublattice. An open transport segment does not have this endpoint property.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{closed_material_loop.pdf}
\caption{The chronological rectangle in the family $F_a\circ G_b$. Its material endpoint is exactly identity, while the pressure-constrained vector endpoint has the stated curvature term. The diagram is a control-space schematic, not a particle trajectory or an executed finite-word computation.}\label{fig:closed-loop}
\end{figure}
\subsection{An exact two-mode example}
Let $J(x_1,x_2)=(-x_2,x_1)$ and
\[
E_p^c=Jp\cos(p\cdot x),\qquad E_p^s=Jp\sin(p\cdot x).
\]
Define
\begin{align}
B_j={}&K(E_{(0,j)}^c,E_{(1,-j)}^c)\nonumber\\
&-K(E_{(0,j)}^s,E_{(1,-j)}^s).
\label{eq:Bj}
\end{align}
On vertical shear modes its forward coefficient is
\begin{equation}\label{eq:shear-edge}
a_j(n)=-\frac{j^4n(n+1)(2n+1)}
{2(n^2+j^2)((n+1)^2+j^2)}.
\end{equation}
Consequently
\begin{equation}\label{eq:two-mode-L}
L=-\frac{125}{18}B_1+\frac{65}{72}B_2
\end{equation}
satisfies $Lh_1=h_2$ and $Lh_2=-h_1$, for $h_n=(0,\cos nx)$, with the same relations for sine modes. There are no other output frequencies from these four real modes. Thus $e^{(\pi/2)L}$ doubles the selected frequency exactly. This is a full-lattice identity, not a Galerkin projection. Actual finite material words approximate this ideal curvature exponential and retain a nonzero, controlled vector error.

\subsection{Protecting arbitrary finite packets}
The same family shifts any Fourier input only by $\pm(1,0)$. Its off-axis coefficients are rational functions of $j$. Their independence follows by inspecting an uncancelled pole at the largest horizontal index. If there are $d$ edge constraints, control indices among $1,\ldots,4d+4$ suffice. One may therefore activate a selected edge while setting every other edge incident to a chosen finite block, including its exterior boundary, to zero. Rotating the construction gives vertical edges.

\begin{lemma}[Protected doubling]\label{lem:packet}
For any finite set of canonical nonzero Fourier labels $F$, there is a finite ideal curvature word $W_F$ that sends both normalized real phases at $p$ to the same phases at $2p$, for all $p\in F$. It preserves a finite block containing the packet and has no leakage from that block. No assertion is made that its action vanishes on the exterior.
\end{lemma}
Appendix~\ref{app:fourier} proves the coefficient formula, interpolation, and routing statement. A connected lattice graph avoiding zero supplies the needed signed coordinate rotations. Both real phases undergo the same transformation; independent arbitrary control of the cosine and sine copies is unnecessary and is not asserted.

The algebraic statement is converted into a PDE building block as follows.
\begin{proposition}[Actual finite-packet stage]\label{prop:packet-interface}
Fix a finite packet $F$ and a finite Sobolev cutoff $s_0$. For sufficiently high finite order $q$ and any tolerance $\delta>0$, protected doubling can be approximated on the packet by an actual smooth material stage $V$ with exactly identity parcel endpoint. Complete and partial stages, and their inviscid inverses, have full-space scaled Sobolev bounds independent of integer carrier and accuracy, after the order-dependent small-side thresholds are imposed. Its unit-scale material path cost is at most $A_{F,q,s_0}\delta^{-1/q}$ for $0<\delta\le1$.
\end{proposition}
The constants may depend on the finite packet and derivative cutoff. Appendix~\ref{app:continuum-packet-interface} proves this statement using bounded projection transport for closed endpoints. Bounds on partial stages are separate transport estimates. This distinction is essential when viscosity acts throughout an active word, rather than only at its endpoint.

\section{The fixed drift and fixed dissipative data}\label{sec:construction}
There are two tasks: choose a fixed datum that absorbs every finite-word error, and arrange enough diffusion at progressively finer scales. The active closed stages achieve transfer and exact material return; the zero-drift holds dissipate the transferred packet. Appendix~\ref{app:continuum} gives the full proof.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{construction_schedule.pdf}
\caption{One stage of the fixed schedule. An active material loop approximately transfers the reference packet to twice its frequency; a zero-drift hold damps each label by its own heat multiplier, represented by the diagonal coefficient contraction $H_n^\nu$. Actual transfer errors retain their full Fourier support and are controlled by contraction. This is a schematic of the proof, not a simulated solution.}\label{fig:construction-schedule}
\end{figure}

\subsection{Correcting the initial datum once}
Let $J_n$ dilate all nonzero Fourier labels by $2^n$. At carrier $k_n=2^{n-1}$, choose an actual closed stage $V_n$ approximating doubling on a slowly expanding finite packet. Put
\begin{equation}\label{eq:corrected-data}
\mathcal T_n=V_n\cdots V_1,\qquad
\mathcal Q_n=\mathcal T_n^{-1}J_n.
\end{equation}
The operators $\mathcal Q_n$ are isometries. Once a finite core has been activated, the exact identity
\begin{align}
\mathcal Q_n-\mathcal Q_{n-1}
={}&\mathcal T_{n-1}^{-1}V_n^{-1}
(J_n-V_nJ_{n-1})
\label{eq:correction-difference}
\end{align}
controls its correction. Stage tolerances decrease quickly enough to absorb the whole inverse prefix in every fixed Sobolev norm. Thus $\mathcal Q_n\to\mathcal Q$ strongly on $\HH$, and the images of finite Fourier data converge in every $H^s$. This gives the smooth orthonormal basis. Including $E_0$ from the first stage and making the summed errors less than $\eta$ proves \eqref{eq:nearidentity}.

\subsection{A fixed schedule of active stages and holds}
Width-dependent stability constants matter. A fixed-rank exponential prefix bound cannot simply be reused as the packet grows. The activation thresholds instead ensure that the first two stage Sobolev constants grow at most linearly with the stage number. The resulting finite-prefix bound is
\begin{equation}\label{eq:prefix-bound}
\sup_{t\le t_m}\norm{z_m(t)}_{H^1}
\le C_R e^{A m\log(m+e)}\norm f_2,
\end{equation}
where $z_m$ starts from the auxiliary datum $\mathcal Q_m f$. The physical datum remains $\mathcal Qf$ throughout the viscosity limit.

Assign active durations and zero-drift holds
\begin{equation}\label{eq:schedule}
\sigma_n=n^{-6}e^{-n/\log(n+e)},\qquad r_n=n^{-2}.
\end{equation}
Their sum is finite. The unit-scale word costs and each fixed derivative overhead grow as $e^{o(n)}$. Spatial rescaling therefore gives, for fixed $j$ and $\alpha<1$,
\begin{equation}\label{eq:drift-regularity}
\sup_{\text{stage }n}\norm{\partial_t^jU}_{C^\alpha}
\le C_{j,\alpha}2^{-(1-\alpha)n}e^{o(n)}\to0.
\end{equation}
Flat pulse joins and extension by zero prove the stated time regularity. Each complete active stage returns all parcels; its excursion has size at most $2^{-n}e^{o(n)}$. The vanishing excursion tail gives unique continuation of every trajectory through $T$ and the identity terminal map. This proof of uniqueness uses the construction, not an Osgood criterion.

\subsection{Two cutoffs in the viscosity estimate}
The drift, all stage tolerances and the corrected datum are already fixed. The integers $m=m(\nu)$ and $N=N(\nu)$ used below only divide the proof. The first ends an early interval on which the entire inviscid prefix can be compared with the viscous solution; the second identifies a later heat hold strong enough to remove the reference packet. Neither cutoff changes the drift or initial data.

The heat holds are treated exactly on the ideal packet. A label $p$ receives multiplier $\exp(-\nu|p|^24^n/n^2)$ at hold $n$. These multipliers are unequal; the comparison uses the diagonal coefficient contraction. With $R_m$ the tail of the stage errors, one obtains
\begin{align}
\norm{F_\nu\mathcal Q f}_2/\norm f_2
\le{}&2R_m+C_R\sqrt\nu e^{Am\log(m+e)}\nonumber\\
&+C_R\nu\sum_{n\le N}4^n(n+e)\sigma_n
+e^{-\nu4^N/N^2}.
\label{eq:master-bound}
\end{align}
The first term has two sources: replacing $\mathcal Qf$ by the auxiliary datum $\mathcal Q_mf$, and summing the later transfer defects. The remaining terms account for finite-prefix viscosity, active-stage viscosity, and energy remaining in the ideal packet after a heat hold. Only the reference state stays in the protected packet. All frequencies of the actual error are retained and carried by $L^2$ contraction; the explicit recurrence in Appendix~\ref{app:continuum-terminal} makes this step precise.

Choose the least sufficiently large integer $N$ with $\nu4^N\ge N^4$ and take $m=\lfloor\kappa N/\log(N+e)\rfloor$, with fixed small $\kappa>0$. Then $N\asymp L_\nu$. The rounded choice works for every sufficiently small viscosity. The four terms in \eqref{eq:master-bound} give \eqref{eq:main-rate}; density and contraction give \eqref{eq:main-loss}. No limiting energy is lost on a fixed smooth prefix, so the dissipation measure concentrates at $T$.

\subsection{Scalar return through the terminal time}
For a smooth scalar datum, let $p_m=\int_{t_m}^T\norm{U(t)}_\infty\dd t$. Comparison on the tail with the stationary function $\theta_0$ gives
\begin{align}\label{eq:scalar-main-tail}
\norm{\theta_\nu(T)-\theta_0}_2
&\le\norm{\theta_\nu(t_m)-\theta_0}_2
 +p_m\norm{\nabla\theta_0}_2\notag\\
&\quad+\nu(T-t_m)\norm{\Delta\theta_0}_2.
\end{align}
At fixed $m$, exact material closure makes the first term vanish with $\nu$. Then $p_m\to0$ as $m\to\infty$. Density and contraction extend return to every fixed $L^2$ scalar. This argument needs derivatives of the comparison datum, not derivatives of the terminal transported scalar.

\section{Terminal channels and the limit of total loss}\label{sec:terminal}
The main construction has a necessary conservative complement. The endpoint argument applies more generally to a drift that is bounded, smooth on each prefix $[0,t]$ with $t<T$, and has finite material path length $\int_0^T\norm{U(t)}_\infty\dd t$. Inviscid prefixes are assumed unitary on $\HH$. These conditions hold for the drift above.

\begin{theorem}[Terminal adjoint and conservative channel]\label{thm:terminal}
Fix $0<T<\infty$ and a viscosity-independent bounded divergence-free drift $U$, smooth on every prefix $[0,t]$, $t<T$, with unitary inviscid prefix propagation. Let $F_\nu=S_\nu(T,0)$ be the propagator of \eqref{eq:model-vector}. Then there is an isometry $B:\HH\to\HH$ such that
\begin{equation}\label{eq:terminal-limits}
F_\nu^*\longrightarrow B\ \text{strongly},\qquad
F_\nu\longrightarrow B^*\ \text{weakly}.
\end{equation}
Define
\[
\begin{gathered}
\mathcal C=\ran B,\quad \mathcal N=\ker B^*,\\
\mathcal D=\{f:\norm{F_\nu f}_2\to0\}.
\end{gathered}
\]
Then $\HH=\mathcal C\oplus\mathcal N$, $\mathcal D$ is closed,
\begin{equation}\label{eq:inclusions}
\mathcal D\subseteq\mathcal N,
\end{equation}
and $F_\nu B\psi\to\psi$ strongly for every $\psi\in\HH$. In particular, $\mathcal C$ is an infinite-dimensional conservative channel, and every completely dissipated subspace has infinite codimension.
\end{theorem}
For the constructed drift, $\mathcal G\subseteq\mathcal D\subseteq\mathcal N$. Here ``conservative'' means preservation of limiting energy: the input $B\psi$ becomes $\psi$, which need not equal $B\psi$.

The essential estimate is short. For a smooth test vector $\psi$, set $p(t)=\int_t^T\norm{U(s)}_\infty\dd s$. The weak equation gives
\begin{align}\label{eq:terminal-main-tail}
\norm{(F_\nu^*-S_\nu(t,0)^*)\psi}_2
&\le p(t)\norm{\nabla\psi}_2\notag\\
&\quad+\nu(T-t)\norm{\Delta\psi}_2.
\end{align}
The inviscid analogue makes the prefix adjoints Cauchy; their unitary norms make their strong limit $B$ an isometry. First taking $\nu\downarrow0$ on a fixed prefix and then $t\uparrow T$ proves the stated adjoint limit. Appendix~\ref{app:terminal} supplies the details.

The smooth-prefix hypothesis is essential. In the universal scalar dissipator of Hess-Childs and Rowan, rescaled mixing blocks contain interior accumulation times~\cite[Definition~2.11 and Remark~2.1, arXiv version]{HessChildsRowan2025}. Unitary inviscid propagation on every prefix up to the final observation time is therefore unavailable. Their universal scalar loss does not contradict the terminal isometry proved here; finite material path alone is not the distinguishing hypothesis.

Weak terminal disappearance is therefore necessary for complete energy loss, but has not been proved sufficient. The largest space on which $F_\nu f\to B^*f$ strongly is exactly $\mathcal C\oplus\mathcal D$. Equivalently,
\begin{equation}\label{eq:completeness}
\begin{aligned}
\mathcal D=\mathcal N
&\ \Longleftrightarrow\ F_\nu\to B^*\text{ strongly on }\HH\\
&\ \Longleftrightarrow\ F_\nu^*F_\nu\to P_{\mathcal C}
\text{ strongly on }\HH.
\end{aligned}
\end{equation}
The construction does not establish these equivalent conditions. Positive residual energy may escape to high frequencies while every fixed Fourier coefficient vanishes. An abstract contraction example in Appendix~\ref{app:terminal} demonstrates why the known operator limits alone cannot exclude that possibility; it is not claimed to be a realization by this PDE.

Physical reversal makes the distinction visible. Set $U^R(t)=-U(T-t)$ and retain positive diffusion. Its endpoint is $F_\nu^*$ by parabolic adjoint duality. The reversed block has its scale accumulation at the initial endpoint, so the smooth-prefix hypothesis is not applied to it from time zero. Reverse followed by forward gives $F_\nu F_\nu^*f\to f$ strongly for every fixed $f$. Forward followed by reverse gives $F_\nu^*F_\nu(c+d)\to c$ for $c\in\mathcal C$, $d\in\mathcal D$. A global projection statement would require \eqref{eq:completeness}. Adjoint compositions also occur in scalar dissipation constructions~\cite{HessChildsRowan2025}; here their scope is tied to the established terminal channels.

\section{Energy losses encoded in initial data}\label{sec:profiles}
Repeat the same block $U$ periodically with period $T$. Flat time endpoints preserve its time regularity into each $C^\alpha$; spatial accumulation now occurs at every cycle boundary. The parameters of the drift do not depend on the requested loss sequence.

\begin{theorem}[Cycle energy profiles]\label{thm:profiles}
Fix a unit vector $g\in\mathcal G$. For any sequence $a_m\ge0$ with $\sum_{m\ge1}a_m<\infty$, the fixed datum
\begin{equation}\label{eq:profile-datum}
f_a=\sum_{j\ge0}\sqrt{2a_{j+1}}\,B^jg
\end{equation}
belongs to $\HH$ and has energy $\norm{f_a}_2^2/2=\sum_m a_m$. Its viscous cycle losses
\[
d_m^\nu(f_a)=\nu\int_{(m-1)T}^{mT}
\norm{\nabla v_\nu(t;f_a)}_2^2\dd t
\]
satisfy
\begin{equation}\label{eq:histogram}
\sum_{m\ge1}|d_m^\nu(f_a)-a_m|\longrightarrow0.
\end{equation}
The physical-time dissipation measures converge weakly, with tightness at infinity, to $\sum_m a_m\delta_{mT}$. Every scalar returns at each fixed cycle endpoint as viscosity vanishes.
\end{theorem}
Because $g\in\ker B^*$, the states $B^jg$ are orthonormal. The strong limit removes the head $g$ and shifts every delayed state down by one. This is the wandering-vector part of classical isometry theory~\cite{Sarkar2014}, applied to the PDE terminal limits. On the closed span of $B^j\mathcal G$, the convergence of $F_\nu^m f$ to $(B^*)^m f$ is uniform over $m\ge0$ for each fixed $f$. The proof combines finite-power convergence with decay of the limiting backward shift. Poincar\'e decay at each positive viscosity ensures that the histogram and its target have the same total mass; finite-bin convergence then gives \eqref{eq:histogram}.

For example, the target losses $(1/4,1/4,1/2)$ are encoded by
\[
f=2^{-1/2}g+2^{-1/2}Bg+B^2g.
\]
Its three orthogonal components disappear in cycles one, two and three, respectively. Figure~\ref{fig:cycle-profile} displays this limiting energy accounting.

The exact data in \eqref{eq:profile-datum} are guaranteed in $L^2$. Even when $g$ is smooth, $B^jg$ has not been shown to preserve positive Sobolev regularity. Smooth preparation has a useful quantitative substitute. For arbitrary $h,f\in\HH$, the energy identity gives
\begin{equation}\label{eq:histogram-stability}
\sum_m|d_m^\nu(h)-d_m^\nu(f)|
\le\tfrac12\norm{h-f}_2\norm{h+f}_2.
\end{equation}
Thus a fixed smooth approximation $\norm{h-f_a}_2\le\delta$ has limiting histogram error at most $\delta(\norm{f_a}_2+\delta/2)$. This is an error bound, not exact smooth profile realization. Likewise, weak convergence to atomic time measures is not total-variation convergence of continuous densities to atoms, and infinitely many cycles are not compressed into finite physical time.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{cycle_energy_profile.pdf}
\caption{The target losses $(1/4,1/4,1/2)$ of Theorem~\ref{thm:profiles}. The upper ladder shows the backward-shift mechanism. Bars give the prescribed limiting cycle losses; the lower panel gives the corresponding energy at cycle endpoints. These values describe the analytic terminal construction, not a simulated positive-viscosity PDE trace or evaluated spatial Fourier data.}\label{fig:cycle-profile}
\end{figure}
\section{A finite certificate and its cost}\label{sec:finite}
The infinite construction does not give numerical activation thresholds. A separate retained finite construction supplies explicit constants on the unchanged four-dimensional real core at labels $(1,0)$ and $(1,1)$. Three protected rotations send it to $(2,0)$ and $(2,2)$, with transferred modes protected as spectators:
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
Step & Active transfer & Spectator label\\
\midrule
1 & $(1,0)\to(2,0)$ & $(1,1)$\\
2 & $(1,1)\to(2,1)$ & $(2,0)$\\
3 & $(2,1)\to(2,2)$ & $(2,0)$\\
\bottomrule
\end{tabular}
\end{center}
Both real phases follow each transfer, and all incident exterior edges are suppressed.

For shear controls with frequencies $p,q$, put $\Lambda=|p|^2+|q|^2$ and $r=(100\Lambda)^{-1}$. The actual closed-loop endpoint $H_\epsilon$ obeys the full-space bound
\begin{equation}\label{eq:explicit-loop}
\norm{H_\epsilon-I-\epsilon^2K}_{2\to2}
\le4r^{-3}\epsilon^3,\qquad 0\le\epsilon\le r/2.
\end{equation}
The constants remain valid after integer carrier scaling, including all frequencies outside the carrier sublattice. Appendix~\ref{app:finite} proves this analytic bound and supplies the rational coefficients and repetition rule.

For any $0<\eta\le1/100$, carrier $k\in\mathbb N$, $k\ge1$, and duration $T_0>0$, the resulting finite smooth drift has identity parcel endpoint and satisfies
\begin{equation}\label{eq:finite-pump}
\norm{F_\nu^{\rm fin}f-\mathcal J_kf}_2
\le(\eta+27\nu k^2T_0)\norm f_2,
\quad f\in E_k,
\end{equation}
where $E_k$ contains the normalized sine/cosine modes at $k(1,0)$ and $k(1,1)$, and $\mathcal J_k$ preserves phase and polarization orientation while sending those labels to $2k(1,0)$ and $2k(1,1)$. For scalars,
\begin{equation}\label{eq:finite-scalar}
\norm{\theta_\nu(T_0)-\theta_0}_2
\le3\nu k^2T_0\norm{\theta_0}_{H^2_k}.
\end{equation}
The norm uses weight $(1+|\xi|^2/k^2)^2$. For fixed finite control this is a frequency transfer, not anomalous dissipation: the inviscid endpoint preserves norm. At $\eta=1/100$, the explicit sufficient construction uses approximately $1.378\times10^{35}$ primitive four-segment loops. That word was not executed or simulated. Exact arithmetic verifies its coefficients and conservative budget; the count is an upper bound, not a lower bound on required resources.

The terminal theorem also gives a useful obstruction to overinterpreting a finite pump. If a continuation meeting its hypotheses has remaining material path $P_{\rm tail}$, let $F_\nu$ now denote the endpoint of that finite prefix followed by the continuation. Then
\begin{equation}\label{eq:tail-obstruction}
\liminf_{\nu\downarrow0}\norm{F_\nu f}_2
\ge(1-\eta-2\sqrt2\,kP_{\rm tail})_+\norm f_2.
\end{equation}
For $\eta=1/100$ and $P_{\rm tail}\le1/(8k)$, at least $15129/40000$ of the input energy remains. This condition has not been certified for the actual infinite drift of Theorem~\ref{thm:construction}. It limits only continuations satisfying the stated path budget.

\section{Discussion}\label{sec:discussion}
For a smooth incompressible flow, identity of the terminal material map implies inviscid scalar return. Our construction preserves that return in the zero-diffusivity limit while allowing complete vector energy loss on selected data. Pressure does no net work in the energy identity, but its projection changes the field during closed material excursions. A sequence of protected transfers places selected vector energy at frequencies where short positive-viscosity holds remove it, while scalar fields retain exact inviscid return at every completed stage.

The data correction is essential. It absorbs the full errors of finite words before viscosity is chosen and produces one fixed smooth basis of completely dissipated data. The near-identity estimate on a prescribed core yields arbitrarily small residuals there, with a tolerance-dependent drift. It does not prove exact zero residual on the unchanged core for one drift. The surviving isometric channel rules out a universal dissipator in the smooth-prefix, finite-path class.

Two remaining questions have distinct mathematical content. First, a PDE-specific spectral-tail estimate could determine whether $\mathcal D=\ker B^*$ for this construction. Weak endpoint convergence and abstract isometry theory cannot supply it. Second, more efficient closed-loop control could improve the relation between data regularity and drift modulus, or produce useful finite control costs. The existing all-$C^\alpha$ construction should not be combined with a separate near-logarithmic-modulus branch to claim both properties simultaneously. The companion deferred-findings note preserves that branch and its precise limits.

The setting remains a prescribed, nonautonomous drift with increasingly fine spatial controls. It gives no self-consistent Euler or Navier--Stokes result, no uniform finite-$q$ Sobolev budget, and no experimentally efficient implementation. These are changes of mathematical problem, not consequences of the construction. The strongest immediate use of the manuscript is as an explicit mechanism and a set of analytic interfaces for researchers studying the same passive-vector equation.

\section{Verification, contributions and availability}\label{sec:verification}\label{sec:method}
The analytic proofs extend beyond the sixteen supplied Lean~4~\cite{Lean2021} and mathlib~\cite{Mathlib2020} modules for finite Fourier/material identities and conditional Hilbert-space consequences. The PDE cascade, terminal adjoint construction and scalar return through accumulation are not formalized; Appendix~\ref{app:formal} maps the exact scope and retained build evidence. The review replayed finite coefficient/budget checks, not a PDE simulation or Lean build.

Mark Gladden developed and directed the AbPh workflow through EQP AI, set its research objectives, and supervised generation, mathematical development, literature comparison, criticism, formalization and manuscript preparation. OpenAI models contributed substantively to derivations, proof drafts, code, literature review, Lean development and writing. The retained critics and historical blinded assessments of the early lineage, together with this independent AI assessment, are internal AI and computational controls, not external human peer review. The historical blinded assessments do not cover the complete developed lineage.

The editable package contains the article and appendices, figure code, assessment and change log, source/version index, check receipts, retained research and formal evidence, and comparison manuscripts. The change log separates exposition from unresolved mathematical questions; new comparison sources retain their original URLs. No stronger scientific statement is added.

EQP AI supported this work. The author thanks the cited researchers and Lean/mathlib contributors; citation implies neither participation nor endorsement.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Full-lattice Fourier control}\label{app:fourier}
This appendix gives the finite algebra used in Lemma~\ref{lem:packet}. All Fourier operations retain their complete output support. The zero mode is treated by $\mathbb P_0=I$ and $(\mathbb P^\perp)_0=0$.

\subsection{Coefficients and normalization}
For $k\in\Z^2\setminus\{0\}$, write $u_k=Jk\,e^{ik\cdot x}$ and $\phi_k=u_k/|k|$. The first is not normalized. Real normalized phases at a canonical label are
\[
e_{k,c}=\sqrt2\,\frac{Jk}{|k|}\cos(k\cdot x),\qquad
e_{k,s}=\sqrt2\,\frac{Jk}{|k|}\sin(k\cdot x).
\]
For $k=(n,\ell)$ the coefficient of $u_{k+(1,0)}$ in $B_j u_k$, with $B_j$ from \eqref{eq:Bj}, is
\begin{equation}\label{eq:fourier-coefficient}
f_{n,\ell}(j)=\frac{j^2}{2[(n+1)^2+\ell^2]}
\left[
\frac{(n+1)^2(\ell+jn)^2}{(n+1)^2+(\ell-j)^2}
-\frac{n^2[\ell+j(n+1)]^2}{n^2+(\ell+j)^2}
\right],\qquad n\ge1.
\end{equation}
When $n=0$ and $\ell\ne0$, cancel the removable term before evaluating:
\begin{equation}\label{eq:fourier-axis}
f_{0,\ell}(j)=\frac{j^2\ell^2}{2(1+\ell^2)[(j-\ell)^2+1]}.
\end{equation}
Edges with a zero endpoint are zero. The conjugate reversed edge obeys
\begin{equation}\label{eq:fourier-reverse}
f_{-n-1,-\ell}(j)=-\frac{(n+1)^2+\ell^2}{n^2+\ell^2}f_{n,\ell}(j).
\end{equation}
Thus every relevant edge orbit has a representative $n\ge0$, other than $(0,0)$. The forward coefficient on the normalized modes is
\begin{equation}\label{eq:fourier-normalized}
a_{n,\ell}(j)=\frac{|k+(1,0)|}{|k|}f_{n,\ell}(j).
\end{equation}
Its reverse coefficient is its negative, as required by skew-adjointness. At $\ell=0$, \eqref{eq:fourier-normalized} is precisely \eqref{eq:shear-edge}.

To derive \eqref{eq:fourier-coefficient}, first use complex control frequencies $p=(0,j)$ and $q=(1,-j)$. Project the intermediate vector onto its gradient line. The two contributions to the final projected coefficient at $k+p+q$ are
\[
\frac{\det(p,k+q)^2\det(q,k)^2}{|k+p+q|^2|k+q|^2},\qquad
\frac{\det(q,k+p)^2\det(p,k)^2}{|k+p+q|^2|k+p|^2}.
\]
Their difference, multiplied by $1/2$, gives the coefficient. The factor comes from the cosine-minus-sine combination. That combination cancels the difference-frequency shifts, leaving only $k\pm(1,0)$. At a zero intermediate mode the gradient projection is zero, so division by zero is never used. This calculation also derives \eqref{eq:fourier-reverse} and verifies the sine/cosine pairing.

\subsection{Rational independence and finite sampling}
\begin{lemma}\label{lem:fourier-interpolation}
For a finite set $\mathcal E$ of distinct edge representatives $(n,\ell)$ with $n\ge0$, $(n,\ell)\ne(0,0)$, the rational functions $f_{n,\ell}(z)$ are linearly independent over $\R$. If $d=|\mathcal E|$, the matrix of their evaluations at $j=1,\ldots,4d+4$ has row rank $d$.
\end{lemma}
\begin{proof}
Suppose a nontrivial finite linear combination vanishes. Choose the largest horizontal index $N$ whose coefficient is nonzero, and an associated label $(N,\ell)$. At $z_0=\ell+i(N+1)$, its first denominator has a simple pole with residue
\begin{equation}\label{eq:fourier-residue}
\operatorname*{Res}_{z=z_0} f_{N,\ell}(z)
=\frac{z_0^2(N+1)^3(\ell+iN)^2}
{4i[(N+1)^2+\ell^2]}\ne0.
\end{equation}
The excluded origin is the only possible vanishing case for $\ell+iN$. No other first denominator at index at most $N$ has this pole. A second denominator could share it only at index $N+1$, which is absent by maximality. The residue cannot cancel, a contradiction. The same argument applies at $N=0$ using \eqref{eq:fourier-axis}.

After the cancellation at $n=0$, every denominator has degree at most four and no real zero. A common product denominator for $d$ functions has degree at most $4d$, and a linear-combination numerator has degree at most $4d+3$. Vanishing at $4d+4$ distinct positive integers forces that numerator to vanish identically. Independence then proves the rank claim.
\end{proof}
The proof gives a finite exact algorithm: scan the stated positive integers, retain pivot columns, and solve a rational square system. It does not bound its condition number or imply that the first $d$ columns always suffice.

\subsection{Boundary protection and routing}
Interpolation and routing have different roles. Interpolation isolates an adjacent rotation while protecting all incident boundary edges of a finite block. Routing composes those rotations inside a larger block. No Fourier projection is inserted between factors.

Let $S$ be a finite symmetric set of nonzero vertices. Impose constraints on every horizontal edge incident to $S$, including edges joining it to the exterior, modulo conjugate reversal. Omit edges with zero endpoints. Lemma~\ref{lem:fourier-interpolation} gives a finite combination $L=\sum_jc_jB_j$ with unnormalized forward coefficient one on one chosen representative edge and zero on all the others. Since the operator has only nearest horizontal shifts, the span associated with $S$ is invariant. On the chosen normalized pair its angular speed is $a=|k+(1,0)|/|k|$, so time $\pi/(2a)$ produces a positive quarter-turn. It fixes the other modes of the protected block. Reality gives the paired sine and cosine actions.

This is a statement about the continuum curvature operator. There is no final Fourier clipping. The generator can act nontrivially on exterior inputs; it is not asserted to have finite rank. The integer rotation $R(x_1,x_2)=(-x_2,x_1)$, acting on coordinates and vector components, commutes with Leray projection and transfers the construction to vertical edges.

Use canonical labels
\[
\mathcal H_+=\{(n,\ell):n>0,\ \ell\in\Z\}
\cup\{(0,\ell):\ell>0\}.
\]
The nearest-neighbor graph on $\mathcal H_+$ is connected and avoids the origin. Given a finite packet $F$, choose a finite connected vertex set containing $F\cup2F$ and a spare vertex. Extend $p\mapsto2p$ on $F$ to a permutation of this set. If necessary, change the sign assigned to one unselected vector to obtain determinant one. The spare vertex lies outside the prescribed input set, so this sign correction leaves every required positive transfer unchanged. Signed permutations of determinant one are products of coordinate quarter-turns. A rotation between nonadjacent vertices can be moved along a graph path, performed on the final edge, and conjugated back. For each constituent edge impose all the incident protection constraints on the entire chosen vertex set and its negative. The resulting word sends every selected phase to its positive doubled phase and establishes Lemma~\ref{lem:packet}.

The argument uses the same real orthogonal transformation on both phase copies. It makes no claim of arbitrary independent transformations of those copies. At a spatial carrier $k$, replace each control $W(x)$ by $k^{-1}W(kx)$. The same exact identities hold on the carried packet. Errors of actual material-loop implementations live in the full Fourier space and are handled by the analytic estimates of the next appendix.

\subsection{A useful collinear check}
For a shear block with positive labels $1,\ldots,K+1$, the matrix $(a_j(n))_{1\le n,j\le K}$ is invertible. Removing row and column factors reduces this to evaluation of
\[
\frac{1}{(x+n^2)(x+(n+1)^2)},\qquad 1\le n\le K,
\]
at $K$ distinct positive values $x=j^2$. A common denominator leaves a polynomial of degree at most $K-1$; its $K$ roots force it to vanish, and successive outer residues force every coefficient to vanish. At $K=2$ the protected edge reproduces \eqref{eq:two-mode-L}. The general off-axis proof above is needed to protect several noncollinear packets simultaneously.

\section{Closed-loop estimates and the infinite cascade}
\label{app:continuum}

This appendix proves the analytic estimates used to pass from protected finite
Fourier control to a single prescribed drift and fixed dissipative initial data.
The bounded projection transport is classical
\cite{Avron2012,Martin2026}, as is the high-order commutator construction
\cite{ChildsWiebe2013}. The points that require care here are uniformity in the
spatial carrier, control of incomplete words and inverse prefixes, and the order
in which the packet width, approximation order and physical schedule are chosen.
These analytic arguments are outside the accepted formal scope described in the
main text. In this appendix write $P=\mathbb P$ and $P^\perp=I-P$.

\subsection{Conjugated Leray projection on the full Fourier space}
\label{app:continuum-projection}

For an integer $k\ge1$ and integer $s\ge0$, write
\begin{equation}
 \norm{h}_{s,k}^{2}
 =\sum_{\xi\in\Z^2}(1+|\xi|^2/k^2)^s|\widehat h(\xi)|^2,
 \qquad \nabla_k=k^{-1}\nabla.
 \label{eq:cont-scaled-norm}
\end{equation}
The norm is equivalent, with constants depending only on $s$, to the sum of the
$L^2$ norms of $\partial_k^\gamma h$ for $|\gamma|\le s$. We use the Fourier norm
itself when multiplying operator bounds. For $k\ge2$,
\begin{equation}
 \norm{h}_{s,k}\le\norm{h}_{s,k/2}\le2^s\norm{h}_{s,k}.
 \label{eq:cont-change-scale}
\end{equation}

Let $F$ be a smooth volume-preserving torus diffeomorphism isotopic to the
identity, represented by a periodic lift $F(x)=x+f(x)$, and set $C_Fh=h\circ F$, with componentwise composition. To distinguish
this coefficient from the terminal isometry $B$ in the main text, write
$\mathsf B_F=(DF)^{-\mathsf T}$. Define
\begin{equation}
 D_F=\mathsf B_F\nabla,\quad
 E_Fh=\operatorname{div}(\mathsf B_F^{\mathsf T}h),\quad
 A_F=\operatorname{div}(\mathsf B_F^{\mathsf T}\mathsf B_F\nabla).
 \label{eq:cont-elliptic-operators}
\end{equation}
The Piola identity $\sum_j\partial_j(\mathsf B_F)_{ij}=0$ and the chain rule give
$C_F\nabla C_F^{-1}=D_F$, $C_F\operatorname{div}C_F^{-1}=E_F$ and
$C_F\Delta C_F^{-1}=A_F$. Hence, with inverse on mean-zero scalar potentials,
\begin{equation}
 R_F:=C_FPC_F^{-1}=I-D_FA_F^{-1}E_F.
 \label{eq:cont-projection}
\end{equation}
Composition preserves the mean because $F$ preserves volume; the potential
normalization is therefore consistent with conjugation. $R_F$ is an orthogonal
projection on $L^2$.

\begin{lemma}[Uniform full-space projection estimate]
\label{lem:cont-projection}
Let $F(\lambda)$ be a compact finite-dimensional smooth parameter family of
volume-preserving diffeomorphisms sufficiently close to identity. Suppose the
finite spatial and parameter derivatives under consideration are bounded and the
associated elliptic matrices have a common positive lower bound. For the
periodic rescaling
\[
 F^{(k)}(x)=x+k^{-1}\bigl(F(kx)-kx\bigr),
\]
every fixed finite parameter derivative of $R_{F^{(k)}}$ is bounded as an
operator on $H^s_k$, uniformly in integer $k$. The dependence on parameters is in
operator norm. The conclusion holds on the entire Fourier space, including
frequencies outside $k\Z^2$.
\end{lemma}

\begin{proof}
Put $a=\mathsf B_F(kx)^{\mathsf T}\mathsf B_F(kx)$ and
$b=\mathsf B_F(kx)^{\mathsf T}$. For a vector input $h$, solve
\begin{equation}
 \operatorname{div}_k(a\nabla_k u)=\operatorname{div}_k(bh),
 \qquad\int_{\T^2}u=0.
 \label{eq:cont-gradient-problem}
\end{equation}
Testing by $u$ yields
$\norm{\nabla_k u}_2\le c\norm{h}_2$, with $c$ depending on ellipticity and
$\norm{b}_\infty$, but not on $k$. For a scaled multi-index $\gamma$,
$v_\gamma=\partial_k^\gamma u$ solves the same elliptic equation with vector
right-hand side
\begin{equation}
 \partial_k^\gamma(bh)
 -\sum_{0<\zeta\le\gamma}{\gamma\choose\zeta}
    (\partial_k^\zeta a)\nabla_k\partial_k^{\gamma-\zeta}u.
 \label{eq:cont-gradient-induction}
\end{equation}
Every gradient in the sum has lower derivative order. Induction, followed by
multiplication by $\mathsf B_F(kx)$, proves
\[
 \norm{\mathsf B_F(kx)\nabla_k u}_{s,k}\le C_s\norm{h}_{s,k}.
\]
No bound on $u$ itself is required. In particular, no Poincar\'e constant for
$\nabla_k$ enters; such a constant would introduce an unwanted power of $k$.

For a parameter $\lambda_i$ and fixed $h$, the differentiated equation has
vector right-hand side
\begin{equation}
 (\partial_{\lambda_i}b)h
 -(\partial_{\lambda_i}a)\nabla_k u.
 \label{eq:cont-parameter-gradient}
\end{equation}
Higher parameter derivatives involve only already controlled lower parameter
derivatives of the gradient. Applying the same spatial induction proves all
fixed finite bounds. Finally, subtract the equations at two parameter values
and use the coefficient Taylor remainder in their difference equation. The
same gradient estimate bounds the operator remainder by the coefficient
remainder. Iterating this argument proves operator-norm differentiability and
its higher-order versions. This uses the gradient sandwich in
\eqref{eq:cont-projection}, rather than norm differentiability of composition.
\end{proof}

\subsection{Closed endpoints and incomplete words}
\label{app:continuum-loop}

Let $F_t$ be the material flow of a smooth prescribed divergence-free velocity,
$C_t=C_{F_t}$, and $R_t=C_tPC_t^{-1}$. If $\dot f=-PL_{U(t)}f$ and $Pf=f$, then
$w=C_tf$ satisfies
\[
 \dot C_t=C_tL_{U(t)},\qquad
 \dot R_t=C_t[L_{U(t)},P]C_t^{-1},\qquad
 \dot w=\dot R_tw.
\]
Differentiating $R_t^2=R_t$ gives $R_t\dot R_tR_t=0$. Since $R_tw=w$,
\begin{equation}
 \dot w=[\dot R_t,R_t]w.
 \label{eq:cont-kato}
\end{equation}
The full operator equation
$\dot W_t=[\dot R_t,R_t]W_t$, $W_0=I$, has a bounded generator on each scaled
Sobolev space by Lemma~\ref{lem:cont-projection}. Its generator is skew-adjoint
on $L^2$, so $W_t$ is unitary there, and differentiation gives
$R_tW_t=W_tP$. The physical vector propagator is $C_t^{-1}W_t$ on divergence-free
data. If the material path closes, $F_{\mathrm{end}}=I$, then
\begin{equation}
 S_{\mathrm{loop}}=W_{\mathrm{end}}\big|_{\operatorname{ran}P}.
 \label{eq:cont-closed-endpoint}
\end{equation}
The endpoint therefore admits operator-norm Taylor estimates on $H^s_k$.
An open path need not do so: even the translation group fails operator-norm
continuity on a fixed Sobolev space. For incomplete words we use a separate
transport norm bound, not an endpoint Taylor expansion.

For smooth divergence-free controls $V,W$, the chronological material word
$V,(F_\epsilon)_*W,-V,-W$, with each segment run for side time $\epsilon$, closes
exactly. Its vector endpoint has second coefficient
\begin{equation}
 K(V,W)=PL_{[V,W]}-[PL_V,PL_W]
       =PL_VP^\perp L_W-PL_WP^\perp L_V,\qquad P^\perp=I-P.
 \label{eq:cont-curvature}
\end{equation}
One can compute this coefficient on smooth Fourier fields and then identify it
with the bounded norm derivative of \eqref{eq:cont-closed-endpoint}. Finite real
linear combinations of such curvatures are obtained by concatenating primitive
loops, rescaling their sides, and reversing orientation for negative
coefficients. Every material endpoint remains exactly identity. Reversing a
word implements its inviscid inverse; no backward diffusion is used.

\begin{lemma}[High-order closed words and stable stages]
\label{lem:cont-high-order}
Fix a finite curvature combination $L$ realized by closed loops. For every
finite $q\ge1$ and $s\ge0$ there are closed words $S_q^{(k)}(\epsilon)$ and
finite constants, uniform in integer carrier $k$, such that
\begin{equation}
 \norm{S_q^{(k)}(\epsilon)-e^{\epsilon^2L^{(k)}}}_{H^s_k\to H^s_k}
 \le C_{q,s}\epsilon^{q+2}
 \label{eq:cont-word-error}
\end{equation}
for sufficiently small positive $\epsilon$. For any fixed target time $t_*>0$,
a repetition count $m$ and $m\epsilon^2=t_*$ give a complete stage $V$ with
\begin{align}
 \norm{V^{\pm1}}_{H^s_k\to H^s_k}&\le M_s,
 \label{eq:cont-stage-stability}\\
 \norm{V-e^{t_*L^{(k)}}}_{H^s_k\to H^s_k}&\le E_{q,s}\epsilon^q.
 \label{eq:cont-stage-accuracy}
\end{align}
After reducing the finite-order side threshold, $M_s$ and the bounds for all
partial stages and their inverses are independent of $q\ge s$, $m$, and $k$.
The side thresholds and approximation constants need not be uniform in $q$.
\end{lemma}

\begin{proof}
A base closed word satisfies $S_1(\epsilon)=I+\epsilon^2L+O(\epsilon^3)$ in each
fixed Sobolev operator norm. If $d=q+2$, set
\[
 a_d=(2-2^{2/d})^{-1/2},\qquad b_d=2^{1/d}a_d,
\]
and recursively define
\begin{equation}
 S_{q+1}(\epsilon)=S_q(a_d\epsilon)S_q(b_d\epsilon)^{-1}S_q(a_d\epsilon).
 \label{eq:cont-order-recursion}
\end{equation}
Here the logarithm is legitimate for the bounded closed endpoint near identity.
If $\log S_q(\epsilon)=\epsilon^2L+\epsilon^dE_d+O(\epsilon^{d+1})$, the identities
$2a_d^2-b_d^2=1$ and $2a_d^d-b_d^d=0$ preserve the leading term and cancel the
first error. Commutators involving $L$ and $E_d$ start at degree $d+2$; the
leading $L$ terms commute. Induction gives \eqref{eq:cont-word-error}. This is the
standard order-raising argument applied after exact material closure.

Let $\ell_s$ bound $\norm{L^{(k)}}_{H^s_k\to H^s_k}$. Reduce the threshold for
order $q$ so that for every $s\le q$ both forward and inverse remainders are at
most $\epsilon^2$. Then
\[
 \norm{S_q^{(k)}(\epsilon)^{\pm1}}_{H^s_k\to H^s_k}
 \le e^{(\ell_s+1)\epsilon^2}.
\]
Repetition gives $M_s=e^{(\ell_s+1)t_*}$. Telescoping the product against its
ideal exponential gives \eqref{eq:cont-stage-accuracy}. This argument is made
in the fixed Fourier norm \eqref{eq:cont-scaled-norm}; norm-equivalence factors
are not multiplied once per repetition.

An unfinished individual word has a standard finite-time transport bound
$\exp(C_{q,s}\epsilon)$ on $H^s_k$, forward and backward. The controls, their
pushforwards, and the finite number of segment lengths are fixed at each order.
Further reducing the threshold makes this bound at most two for $s\le q$.
A partial repeated stage consists of completed words and one incomplete word,
so its norm and inverse norm are at most $2M_s$. Flat time reparametrizations
preserve the inviscid maps and exact material endpoints.
\end{proof}

\subsection{The finite packet interface}
\label{app:continuum-packet-interface}

Let $\mathcal H_+=\{(n,l):n>0\}\cup\{(0,l):l>0\}$ be the chosen half-lattice and
identify $\HH$ with the real sine/cosine coefficient space on $\mathcal H_+$.
For a finite set $F\subset\mathcal H_+$, the protected curvature construction in
the main text gives a finite ideal word $W_F$ that sends both real phases of
$e_p$ to those of $e_{2p}$ for every $p\in F$. The constraints include all
incident exterior edges; no Fourier truncation is imposed on the physical
operator. Its action elsewhere is allowed to be nonzero.

Apply Lemma~\ref{lem:cont-high-order} to every exponential in this finite word.
For a prescribed derivative cutoff $s_0$, sufficiently high order $q\ge s_0$,
and $0<\delta\le1$, the resulting actual material stage $V$ has exact material
closure and
\begin{equation}
 \norm{(V-W_F^{(k)})J_{F,k}}_{\ell^2(F;\R^2)\to H^s_k}\le\delta,
 \qquad 0\le s\le s_0.
 \label{eq:cont-packet-accuracy}
\end{equation}
Here $J_{F,k}$ inserts the selected coefficients at carrier $k$. Complete and
partial stages and their inverses have finite bounds $C_{F,s}$, independent of
$k$, $\delta$, and the sufficiently high approximation order after its
small-side thresholds are imposed. These constants may grow with $F$.

Indeed, each fixed ideal exponential has a fixed target time and a stability
bound independent of approximation order. Multiplying the finitely many such
bounds gives $C_{F,s}$. Assigning a fixed fraction of the allowed error to each
factor and telescoping proves \eqref{eq:cont-packet-accuracy}. If a repeated
order-$q$ word has $m\epsilon^2=t_*$, its unit-scale path length is a fixed
order-dependent multiple of $m\epsilon=t_*/\epsilon$. The accuracy bound
therefore supplies
\begin{equation}
 D\le A_{F,q,s_0}\delta^{-1/q}.
 \label{eq:cont-packet-cost}
\end{equation}
The fixed constants include interpolation coefficients, graph routing, rotation
times, pulse lengths and derivatives. No effective bound uniform in packet size
or approximation order is asserted. A carrier-independent endpoint estimate
alone would not suffice: the partial-stage bounds are needed in both viscous
comparisons below.

\subsection{One schedule chosen before viscosity}
\label{app:continuum-schedule}

Fix a prescribed finite Fourier core $E_0$ and $0<\eta<1$. Choose nested finite
sets $F_\ell\subset\mathcal H_+$ exhausting the half-lattice, with $F_1$ containing
the support of $E_0$. All constants in this subsection are fixed before $\nu$
is chosen.
\begin{center}\small
\begin{tabularx}{0.94\textwidth}{@{}lX@{}}
\toprule
Chosen quantity & Dependence and purpose\\
\midrule
$F_\ell,\ C_{F_\ell,s}$ & Finite packet and stable full/partial-stage bounds, chosen first.\\
$b_\ell,\ a_\ell,\ q_\ell$ & Bounds for inverse prefixes, error decay and finite approximation order.\\
$K_\ell$ & Remaining word, small-side and pulse constants, after the order is fixed.\\
$n^{\rm act}_\ell$ & Delayed activation large enough to absorb those finite constants.\\
$\delta_n,\ \sigma_n,\ r_n$ & Stage error, active duration and hold duration defining the single drift.\\
$m(\nu),\ N(\nu)$ & Later proof cutoffs only; no drift or datum is changed.\\
\bottomrule
\end{tabularx}
\end{center}
 Enlarge them monotonically so that
\begin{align}
 b_\ell&\ge2+\max_{i\le\ell,\,0\le s\le\max(\ell,2)}\log C_{F_i,s},
 \notag\\
 a_\ell&=4[b_\ell+\ell\log2+\ell+1],
 \label{eq:cont-width-constants}\\
 q_\ell&\ge\max\{2,\ell,q_{\ell-1}+1,\lceil\ell^2a_\ell\rceil\}.
 \notag
\end{align}
The constants $C_{F_i,s}$ are selected first and do not depend on $q_\ell$.
Collect the finite word coefficients, approximation constants, side thresholds,
pulse lengths and fixed spatial/time derivatives through order $\max(\ell,2)$
into a finite number $K_\ell$. Include the fixed factors introduced by a
chosen $0<d\le\eta/2$.

Select increasing integers $n^{\rm act}_\ell\to\infty$ so large that, for $\ell\ge2$,
\begin{equation}
 n^{\rm act}_\ell\ge\ell,\qquad n^{\rm act}_\ell\ge e^{b_\ell},\qquad
 \log K_\ell\le n^{\rm act}_\ell/\ell.
 \label{eq:cont-activation}
\end{equation}
Use width one before $n^{\rm act}_2$ and width $\ell$ for
$n^{\rm act}_\ell\le n<n^{\rm act}_{\ell+1}$; call the selected width $\ell_n$. Let
\begin{equation}
 k_n=2^{n-1},\qquad \delta_n=d\exp(-na_{\ell_n}).
 \label{eq:cont-stage-tolerance}
\end{equation}
Choose $V_n$ to realize packet doubling on $F_{\ell_n}$ with this error in all
scaled Sobolev norms through order $\max(\ell_n,2)$.

The unit-scale path cost satisfies
\[
 D_n\le K_{\ell_n}\exp(na_{\ell_n}/q_{\ell_n}).
\]
Consequently, outside the initial finite segment,
$\log D_n/n\le1/\ell_n+1/\ell_n^2\to0$. Inverse relative pulse lengths and every
fixed derivative overhead have analogous estimates
\begin{equation}
 \frac{\log(\text{overhead of fixed derivative order }j)}{n}
 \le\frac1{\ell_n}+\frac{P_j}{\ell_n^2}\longrightarrow0,
 \label{eq:cont-subexponential}
\end{equation}
where $P_j$ is a finite power arising from the repeated word and smooth pulse
reparametrization. Finite word-dependent factors are in $K_\ell$. For a fixed
$j$, only finitely many early widths have not included that derivative order.
Thus every fixed-order overhead is $\exp(o(n))$. This is not a subpower bound
in $n$ and does not imply the stronger near-logarithmic modulus of the deferred
construction.

At derivative orders one and two, \eqref{eq:cont-activation} also gives
\begin{equation}
 C_{F_{\ell_n},1},\ C_{F_{\ell_n},2}\le C_0(n+e),
 \label{eq:cont-low-derivative-constants}
\end{equation}
where $C_0$ absorbs the finite width-one segment. This explicit allowance for
growing packet constants replaces a width-independent stage bound.

\subsection{A fixed corrected isometry with a smooth basis}
\label{app:continuum-corrected-data}

Let $J_n:\HH\to\HH$ be the isometric Fourier dilation $p\mapsto2^np$ on both
real phases, with $J_0=I$. Put
\begin{equation}
 \mathcal T_n=V_n\cdots V_1,\qquad
 \mathcal Q_n=\mathcal T_n^{-1}J_n.
 \label{eq:cont-corrected-approximants}
\end{equation}
Every $\mathcal T_n$ is an $L^2$ unitary and every $\mathcal Q_n$ an isometry.
For a vector $f$ supported in a fixed finite core, once that core is active,
\begin{equation}
 (\mathcal Q_n-\mathcal Q_{n-1})f
 =\mathcal T_{n-1}^{-1}V_n^{-1}(J_n-V_nJ_{n-1})f,
 \qquad
 \norm{(\mathcal Q_n-\mathcal Q_{n-1})f}_2\le\delta_n\norm f_2.
 \label{eq:cont-telescoping}
\end{equation}
Thus $\mathcal Q_n$ converges on the algebraic Fourier span. Uniform boundedness
extends convergence to all of $\HH$, giving an isometry
\begin{equation}
 \mathcal Q_\infty=\operatorname{s-lim}_{n\to\infty}\mathcal Q_n,
 \qquad \norm{\mathcal Q_\infty f}_2=\norm f_2.
 \label{eq:cont-isometry}
\end{equation}
Write $\mathcal Q=\mathcal Q_\infty$ as in the main text. Its range $\mathcal G$ is closed and infinite dimensional. For each fixed finite
core $E_R$, and $m$ after its activation,
\begin{equation}
 \norm{(\mathcal Q_\infty-\mathcal Q_m)f}_2
 \le R_m\norm f_2,\qquad
 R_m=\sum_{n>m}\delta_n\le Ce^{-a_1m},\qquad f\in E_R.
 \label{eq:cont-data-tail}
\end{equation}
This estimate is not asserted uniformly for all infinite Fourier supports.
Because $E_0$ is active from the first stage, telescoping starts at
$\mathcal Q_0=I$, and
\begin{equation}
 \norm{(\mathcal Q_\infty-I)|_{E_0}}_{2\to2}
 \le\sum_{n\ge1}\delta_n<\eta.
 \label{eq:cont-near-identity}
\end{equation}

To obtain smoothness, fix $s$ and $E_R$. For all sufficiently late $n$,
$\ell_n\ge\max(s,R)$, after relabeling the nested cores if necessary. Apply the
full inverse-prefix bounds in \eqref{eq:cont-telescoping}, converting adjacent
scaled norms by \eqref{eq:cont-change-scale}. Monotonicity of $b_\ell$ and the
finitely many early exceptional stages give
\begin{align}
 \norm{(\mathcal Q_n-\mathcal Q_{n-1})f}_{H^s}
 &\le C_{R,s}\exp\{n(b_{\ell_n}+s\log2)-na_{\ell_n}\}\norm f_2
 \notag\\
 &\le C_{R,s}e^{-3na_{\ell_n}/4}\norm f_2.
 \label{eq:cont-smooth-summability}
\end{align}
The increments are summable in every fixed $H^s$. Therefore the images of the
canonical real Fourier basis are smooth and form an orthonormal basis of
$\mathcal G$. Its finite span is smooth and $L^2$ dense in $\mathcal G$.
The whole closed range is not claimed to lie in any fixed positive Sobolev
space. Such an inclusion for a closed infinite-dimensional $L^2$ subspace
would, by the closed graph theorem and compact Sobolev embedding, make its
identity compact. Strong limits of isometries also need not be surjective.
Neither smoothness of the whole range nor surjectivity is used below.

\subsection{Physical timing, unique particles, and scalar return}
\label{app:continuum-timing}

Let
\begin{equation}
 \sigma_n=n^{-6}e^{-\phi(n)},\qquad
 \phi(n)=\frac n{\log(n+e)},\qquad r_n=n^{-2},\qquad
 t_n=\sum_{j\le n}(\sigma_j+r_j),\quad T=\lim_nt_n<\infty.
 \label{eq:cont-timing}
\end{equation}
Run stage $n$ during $\sigma_n$ with flat smooth time pulses, and then set $U=0$
for the hold $r_n$. Use the spatial scaling $k_n^{-1}W(k_nx)$ and the time
amplitudes needed to realize its selected word. The inverse active durations
and all fixed pulse derivatives have logarithms $o(n)$, by
\eqref{eq:cont-subexponential} and \eqref{eq:cont-timing}. Hence for each fixed
$j\ge0$ and $0\le\alpha<1$,
\begin{equation}
 \sup_{\text{stage }n}\norm{\partial_t^jU(t)}_{C^\alpha}
 \le C_{j,\alpha}2^{-(1-\alpha)n}e^{o(n)}\longrightarrow0.
 \label{eq:cont-time-regularity}
\end{equation}
Extension by zero at and after $T$ is therefore in
$C^\infty([0,\infty);C^\alpha)$ for every $\alpha<1$. At $T$, differentiability
follows by integrating the next derivative over the remaining interval and
using its vanishing supremum; flat joins handle the finite segment endpoints.

The material displacement during stage $n$ is at most $2^{-n}e^{o(n)}$.
Each completed stage has exactly identity material map. The late excursions
vanish and their total lengths are summable, so the finite smooth trajectories
extend continuously to $T$. Conversely, any trajectory specified at $T$ must
have that same position at every earlier stage endpoint. Smooth uniqueness on
each finite stage fixes all intermediate positions. This proves forward and
backward uniqueness, including trajectories started at arbitrary times, and
$X(T;0,x)=x$.

For the scalar advection--diffusion equation, fix first a smooth datum
$\theta_0$. On a fixed finite prefix ending at $t_m$, vanishing diffusion and
exact material closure give $\theta_\nu(t_m)\to\theta_0$ in $L^2$. Write
$P_m=\int_{t_m}^T\norm{U(t)}_\infty\,\dd t\to0$. Comparing the scalar equation
on the remaining interval with the stationary function $\theta_0$ and using
its contraction propagator gives
\begin{equation}
 \norm{\theta_\nu(T)-\theta_0}_2
 \le\norm{\theta_\nu(t_m)-\theta_0}_2
       +P_m\norm{\nabla\theta_0}_2
       +\nu(T-t_m)\norm{\Delta\theta_0}_2.
 \label{eq:cont-scalar-return}
\end{equation}
Take $\nu\downarrow0$ with $m$ fixed, then $m\to\infty$. Density and contraction
extend the conclusion to every fixed $\theta_0\in L^2$. The scalar energy
identity then gives zero limiting scalar dissipation under this same drift.

\subsection{Terminal vector estimate with fixed physical initial data}
\label{app:continuum-terminal}

For the bounded divergence-free drift just constructed, denote by
$S_\nu(t,s)$ the positive-viscosity vector evolution. The convection form is
skew on divergence-free fields and bounded from the energy space to its dual.
Galerkin approximation and the energy identity give the unique contraction
evolution, with
\begin{equation}
 \tfrac12\norm{S_\nu(t,0)g}_2^2
 +\nu\int_0^t\norm{\nabla S_\nu(r,0)g}_2^2\,\dd r
 =\tfrac12\norm g_2^2.
 \label{eq:cont-energy}
\end{equation}
No global integrability of $\norm{\nabla U}_\infty$ up to $T$ is needed for this
positive-viscosity statement.

Fix $f\in E_R$ and the physical initial datum $g=\mathcal Q_\infty f$,
independent of $\nu$. For a finite $m$ past its activation, use
$g_m=\mathcal Q_mf$ only as an auxiliary datum. By
\eqref{eq:cont-data-tail}, replacing $g$ by $g_m$ costs at most
$R_m\norm f_2$ at every later time.

Let $z_m$ be the finite-prefix inviscid solution from $g_m$, so
$z_m(t_m)=J_mf$. Estimate it backward from this endpoint. Complete and partial
stage bounds \eqref{eq:cont-low-derivative-constants}, the scale comparison
\eqref{eq:cont-change-scale}, and the finite Fourier support give
\begin{equation}
 \sup_{t\le t_m}\norm{z_m(t)}_{H^1}
 \le C_R(2C_0)^m(m+e)^m\norm f_2
 \le C_Re^{Am\log(m+e)}\norm f_2,
 \label{eq:cont-prefix-sobolev}
\end{equation}
where $A$ is independent of $m$ and $R$. For $w=S_\nu(t,0)g_m-z_m(t)$,
\[
 \tfrac12\frac{\dd}{\dd t}\norm w_2^2+\nu\norm{\nabla w}_2^2
 =-\nu\ip{\nabla z_m}{\nabla w}
 \le\tfrac\nu2\norm{\nabla z_m}_2^2+\tfrac\nu2\norm{\nabla w}_2^2.
\]
Consequently,
\begin{equation}
 \norm{S_\nu(t_m,0)g_m-J_mf}_2
 \le C_R\sqrt\nu\,e^{Am\log(m+e)}\norm f_2.
 \label{eq:cont-prefix-viscosity}
\end{equation}
This estimates an entire finite inverse prefix; it does not differentiate the
limit datum or apply an inverse viscous evolution.

For an active stage with $n>m$, the partial-stage $H^2_{k_n}$ bound gives
$\sup\norm{\Delta z_n}_2\le C_R(n+e)4^n\norm f_2$ on an ideal packet input.
Duhamel's formula and viscous contraction therefore yield
\begin{equation}
 \norm{V_n^\nu J_{n-1}f-J_nf}_2
 \le[\delta_n+C_R\nu(n+e)4^n\sigma_n]\norm f_2.
 \label{eq:cont-active-viscosity}
\end{equation}
Actual defects may contain arbitrarily many frequencies; their entire $L^2$
norm is carried forward by contraction. They are never projected back onto the
ideal packet.

A hold acts diagonally on coefficient labels:
\begin{equation}
 e^{\nu r_n\Delta}J_nf=J_nH_n^\nu f,\qquad
 (H_n^\nu f)_{p,\zeta}
 =e^{-\nu|p|^24^n/n^2}f_{p,\zeta},\quad\zeta\in\{c,s\}.
 \label{eq:cont-diagonal-heat}
\end{equation}
These multipliers are generally unequal. Dilation preserves the label $p$, so
they compose as diagonal contractions on the reference coefficient space.
Since $|p|\ge1$, the product from $m+1$ through $N$ has norm at most
$e^{-\nu4^N/N^2}$.

To make the propagation of errors explicit, set $c_m=f$, $y_m=J_mf$ and, for $n>m$, let
\[
c_n=H_n^\nu c_{n-1},\qquad y_n=J_nc_n.
\]
The coefficient vector remains in $E_R$ and $\norm{c_n}_2\le\norm f_2$.
If $x_n$ is the actual viscous state at $t_n$ started from $g_m$, then
\begin{equation}\label{eq:cont-full-error-recurrence}
\norm{x_n-y_n}_2\le\norm{x_{n-1}-y_{n-1}}_2+
 [\delta_n+C_R\nu(n+e)4^n\sigma_n]\norm f_2.
\end{equation}
This follows by applying the contractive actual stage and hold to the previous
error, and evaluating the local comparison only on $y_{n-1}$. All frequencies
of $x_n-y_n$ remain in the estimate; no projection of the actual solution is
made. Summing the later transfer defects contributes $\sum_{n>m}\delta_n=R_m$;
replacing $\mathcal Q_\infty f$ by $g_m$ contributes the other $R_m$.
Combining with the prefix comparison and contracting after $t_N$ proves
\begin{align}
 \norm{S_\nu(T,0)\mathcal Q_\infty f}_2
 \le\Bigl[&2R_m+C_R\sqrt\nu e^{Am\log(m+e)}
 \notag\\[-2pt]
 &+C_R\nu\sum_{n\le N}4^n(n+e)n^{-6}e^{-\phi(n)}
       +e^{-\nu4^N/N^2}\Bigr]\norm f_2.
 \label{eq:cont-terminal-master}
\end{align}
The sum has been enlarged to begin at one; this only weakens the bound.

For all sufficiently small $\nu$, choose the least integer $N\ge4$ such that
$\nu4^N/N^4\ge1$. Minimality gives
\begin{equation}
 N^4\le\nu4^N\le4N^4,\qquad N\asymp L_\nu:=\log(e/\nu).
 \label{eq:cont-rounded-cutoff}
\end{equation}
The final heat term is at most $e^{-N^2}$. Split the active-error sum at $N/2$.
For its first part use geometric growth of $4^n$ and
$\nu4^N\le4N^4$; for the second use $n\ge N/2$ and monotonicity of $\phi$. This
gives
\begin{align}
 \nu\sum_{n\le N}4^n(n+e)n^{-6}e^{-\phi(n)}
 &\le C N^44^{-N/2}+CN^{-1}e^{-\phi(N/2)}
 \notag\\
 &\le C\exp[-cN/\log(N+e)].
 \label{eq:cont-active-sum}
\end{align}
Take $m=\lfloor\kappa N/\log(N+e)\rfloor$ with fixed sufficiently small
$\kappa>0$. Then $\sqrt\nu e^{Am\log(m+e)}$ is exponentially small in $N$,
whereas $R_m\le Ce^{-a_1m}$. For each fixed core $E_R$, $m$ eventually passes its
activation threshold. Thus there are finite $C_R,\nu_R>0$ and a common $c>0$
such that
\begin{equation}
 \norm{S_\nu(T,0)\mathcal Q_\infty f}_2
 \le C_R\exp\!\left[-c\frac{L_\nu}{\log(e+L_\nu)}\right]\norm f_2,
 \quad f\in E_R,\quad0<\nu<\nu_R.
 \label{eq:cont-finite-core-rate}
\end{equation}
The estimate covers every sufficiently small viscosity, not only a subsequence.
Its constants and onset are not evaluated numerically.

For an arbitrary fixed $f\in\HH$, let $\Pi_R$ be the increasing Fourier-core
projections. Isometry, contraction and \eqref{eq:cont-finite-core-rate} imply
\begin{equation}
 \norm{S_\nu(T,0)\mathcal Q_\infty f}_2
 \le\norm{(I-\Pi_R)f}_2+
 C_Re^{-cL_\nu/\log(e+L_\nu)}\norm{\Pi_Rf}_2.
 \label{eq:cont-density-limit}
\end{equation}
Taking first $\nu\downarrow0$ at fixed $R$, then $R\to\infty$, proves strong
convergence to zero on $\mathcal G=\operatorname{ran}\mathcal Q_\infty$.
This does not imply operator-norm convergence on its unit sphere. By
\eqref{eq:cont-energy}, all the initial energy is dissipated for every fixed
$g\in\mathcal G$. For each $t<T$, the smooth finite-prefix inviscid evolution is
unitary, and finite-prefix viscous convergence extends from smooth data to
$L^2$ by contraction and density. Hence no limiting dissipation occurs before
$T$, and
\begin{equation}
 \nu\norm{\nabla S_\nu(t,0)g}_2^2\,\dd t
 \rightharpoonup \tfrac12\norm g_2^2\delta_T
 \quad\text{on }[0,T].
 \label{eq:cont-atomic-loss}
\end{equation}

\subsection{Unchanged prescribed data and compact families}
\label{app:continuum-compact}

For the original, uncorrected $f\in E_0$, contraction,
\eqref{eq:cont-near-identity} and \eqref{eq:cont-finite-core-rate} give
\begin{equation}
 \norm{S_\nu(T,0)f}_2
 \le\left[\eta+C_{E_0}e^{-cL_\nu/\log(e+L_\nu)}\right]\norm f_2.
 \label{eq:cont-original-core}
\end{equation}
The residual $\eta$ remains after the viscosity limit; reducing it changes the
constructed drift. This conclusion must be kept separate from complete loss on
$\mathcal Q_\infty E_0$.

Finally let $K\subset\HH$ be compact and $\varepsilon>0$, and put
$M=\sup_{f\in K}\norm f_2$. Fourier projections converge uniformly on $K$:
cover $K$ by a finite net, use their norm-one bound, and then approximate each
point of the net. Choose a finite core $E_0$ with
$r=\sup_{f\in K}\norm{(I-\Pi_{E_0})f}_2<\varepsilon/3$, and take
$\eta=\min\{1/2,\varepsilon/[3(M+1)]\}$. The one drift constructed for these
choices satisfies
\[
 \sup_{f\in K}\norm{S_\nu(T,0)f}_2
 \le r+\left[\eta+C_{E_0}e^{-cL_\nu/\log(e+L_\nu)}\right]M.
\]
Its limiting upper bound is less than $\varepsilon$. Thus the quantifiers are
$\forall K\ \forall\varepsilon>0\ \exists U_{K,\varepsilon}$, with $U$ fixed
before viscosity, together with scalar return and the material properties
already proved. The full $L^2$ unit sphere is not compact, and no common drift
as $\varepsilon\downarrow0$ is obtained by this argument.

\section{Terminal channels and cycle losses}\label{app:terminal}

This appendix proves the terminal statements used in Theorems~\ref{thm:terminal}
and~\ref{thm:profiles}. The endpoint argument is independent of the pressure-loop
construction. The profile application additionally needs a nonzero datum that
actually dissipates completely under the chosen drift.

\subsection{The PDE hypotheses and terminal adjoint limit}

Let $\HH=L^2_{\mathrm{div},0}(\T^2;\R^2)$, with normalized measure on
$\T^2=(\R/2\pi\Z)^2$, and let $\mathbb P$ denote the Leray projection.
Fix a divergence-free drift $U$, independent of $\nu$, and put
\[
 A(t)f=\mathbb P(U(t)\cdot\nabla f),\qquad
 \partial_t v_\nu=-A(t)v_\nu+\nu\Delta v_\nu.
\]
We use the following explicit hypotheses. On every $[0,t]$ with $t<T$, the
inviscid propagator $\mathcal T(t)=\mathcal T(t,0)$ is unitary on $\HH$ and
preserves smooth data. The remaining path
\begin{equation}\label{eq:term:path}
 p(t)=\int_t^T\norm{U(s)}_{\infty}\,\dd s
\end{equation}
is finite and tends to zero as $t\uparrow T$. The positive-viscosity
propagators $S_\nu(t)=S_\nu(t,0)$ extend to $T$ as contractions, satisfy the
weak equation and energy identity, and obey
$S_\nu(t)f\to\mathcal T(t)f$ for every fixed $t<T$ and $f\in\HH$.
These assumptions are satisfied by the smooth prefixes and bounded
coefficients used in the retained construction; they are stated separately
to identify the PDE input to the operator conclusions. We write
$F_\nu=S_\nu(T,0)$.

The restriction to mean-zero fields is substantive. The mean is invariant,
since $\int U\cdot\nabla f=0$, and constant vector fields would give an
additional immediate obstruction to complete dissipation.
For smooth $\psi\in\HH$,
$\norm{A(t)\psi}_2\le\norm{U(t)}_\infty\norm{\nabla\psi}_2$.
Skew symmetry of $A(t)$ and unitarity imply
\[
 \frac{\dd}{\dd t}\mathcal T(t)^*\psi
 =\mathcal T(t)^*A(t)\psi.
\]
Consequently,
\begin{equation}\label{eq:term:adjointcauchy}
 \norm{(\mathcal T(t)^*-\mathcal T(s)^*)\psi}_2
 \le\norm{\nabla\psi}_2\int_s^t\norm{U(r)}_\infty\,\dd r
 \quad(s<t<T).
\end{equation}
The adjoints are Cauchy on a dense set. Their common norm bound extends the
limit to every vector, giving
\begin{equation}\label{eq:term:inviscidadjoint}
 B=\operatorname{s-lim}_{t\uparrow T}\mathcal T(t)^*,\qquad B^*B=I.
\end{equation}
The second identity follows by preservation of every norm in the strong
limit. Duality gives $\mathcal T(t)\to B^*$ weakly. In particular $B^*$ is a
coisometry, since $B^*(B^*)^*=I$. No surjectivity of $B$ follows.

For a smooth test vector, the viscous weak equation similarly gives
\begin{equation}\label{eq:term:viscoustail}
 \norm{(F_\nu^*-S_\nu(t)^*)\psi}_2
 \le p(t)\norm{\nabla\psi}_2+
       \nu(T-t)\norm{\Delta\psi}_2.
\end{equation}
On a fixed prefix, strong convergence to the unitary operator
$\mathcal T(t)$ also implies strong convergence of adjoints. Indeed,
\[
 \norm{S_\nu(t)^*\psi-\mathcal T(t)^*\psi}_2^2
 \le 2\norm{\psi}_2^2-
 2\operatorname{Re}\ip{\psi}{S_\nu(t)\mathcal T(t)^*\psi}
 \longrightarrow0.
\]
Combining this with \eqref{eq:term:adjointcauchy} and
\eqref{eq:term:viscoustail} yields
\begin{align}\label{eq:term:quantitativeadjoint}
 \norm{F_\nu^*\psi-B\psi}_2
 &\le\norm{(S_\nu(t)^*-\mathcal T(t)^*)\psi}_2
     +2p(t)\norm{\nabla\psi}_2\notag\\
 &\quad+\nu(T-t)\norm{\Delta\psi}_2.
\end{align}
First let $\nu\downarrow0$ at fixed $t$, then let $t\uparrow T$.
Density and contraction extend the result to all of $\HH$:
\begin{equation}\label{eq:term:limits}
 F_\nu^*\longrightarrow B\quad\hbox{strongly},\qquad
 F_\nu\longrightarrow B^*\quad\hbox{weakly}.
\end{equation}
Thus the argument does not interchange the singular limits in $t$ and $\nu$.
The integral Cauchy argument and the isometry limit are standard functional
analysis; the model-specific step is the tail estimate from its transport
and diffusion operators.

\subsection{A finite-prefix lower bound}
Let $\Pi_M$ project onto Fourier frequencies of radius at most $M$. Applying
\eqref{eq:term:adjointcauchy} to $\Pi_M\psi$ and passing to the terminal limit gives
\[
 \norm{(B-\mathcal T(t)^*)\Pi_M}_{2\to2}\le M p(t).
\]
Taking adjoints yields
\begin{equation}\label{eq:term:lowfrequency}
 \norm{\Pi_M(B^*-\mathcal T(t))}_{2\to2}\le M p(t).
\end{equation}
Suppose an ideal isometric transfer $J$ on a finite input core $E$ has output
supported in this frequency ball and
$\norm{(\mathcal T(t)-J)|_E}_{2\to2}\le\eta$. Then
\[
 \norm{B^*f}_2\ge
 \bigl(1-\eta-Mp(t)\bigr)_+\norm f_2\qquad(f\in E).
\]
Weak convergence of $F_\nu f$ and lower semicontinuity give the same lower
bound for $\liminf_{\nu\downarrow0}\norm{F_\nu f}_2$.
This is the finite-prefix residual test used in Section~\ref{sec:finite}.
It requires the actual tail path bound; a failed sufficient inequality
provides no conclusion about complete dissipation.

\subsection{Conservation, dissipation and the unresolved space}

Set
\begin{equation}\label{eq:term:spaces}
 \mathcal C=\operatorname{ran}B,\qquad
 \mathcal N=\ker B^*,\qquad
 \mathcal D=\{f\in\HH:\norm{F_\nu f}_2\to0\}.
\end{equation}
The range $\mathcal C$ is closed and $\HH=\mathcal C\oplus\mathcal N$.
Contractivity makes $\mathcal D$ a closed linear subspace: if $f_j\to f$ and
$f_j\in\mathcal D$, then
$\limsup_{\nu\downarrow0}\norm{F_\nu f}_2\le\norm{f-f_j}_2$.
Weak convergence in \eqref{eq:term:limits} gives
$\mathcal D\subseteq\mathcal N$.

For every $\psi\in\HH$, norm saturation gives
\begin{align}\label{eq:term:saturation}
 \norm{F_\nu B\psi-\psi}_2^2
 &\le2\norm{\psi}_2^2
      -2\operatorname{Re}\ip{B\psi}{F_\nu^*\psi}
 \longrightarrow0.
\end{align}
Thus $\mathcal C$ is an infinite-dimensional conservative channel for the
chosen drift. Conservation here means preservation of limiting energy;
the output is $\psi$ for the input $B\psi$, and need not equal the input.
Only $L^2$ regularity of this channel is asserted. Equation
\eqref{eq:term:saturation} also shows
$\lim_{\nu\downarrow0}\norm{F_\nu}_{\HH\to\HH}=1$.

The energy identity and weak lower semicontinuity give, for every $f\in\HH$,
\begin{equation}\label{eq:term:energycap}
 \limsup_{\nu\downarrow0}\nu\int_0^T\norm{\nabla v_\nu(t;f)}_2^2\,\dd t
 \le\frac{\norm{f}_2^2-\norm{B^*f}_2^2}{2}
 =\frac{\norm{P_{\mathcal N}f}_2^2}{2}.
\end{equation}
Complete loss on every vector of a dense subset would force $B^*$ to vanish,
contradicting $B^*B=I$. This obstruction applies to the stated smooth-prefix,
finite-path class. It does not rule out complete loss on a prescribed finite
core, or nearly complete loss on a compact family when the drift may depend
on that family and the tolerance.

If $\mathcal G$ is the corrected dissipative space supplied by the cascade,
then
\[
 \mathcal G\subseteq\mathcal D\subseteq\mathcal N,
 \qquad\mathcal C\subseteq\mathcal G^\perp.
\]
In particular $\mathcal G$ has infinite codimension. For $g\in\mathcal G$
and $\psi\in\HH$,
\begin{equation}\label{eq:term:resolvedsum}
 F_\nu(g+B\psi)\longrightarrow\psi,
 \qquad
 \nu\int_0^T\norm{\nabla v_\nu(t;g+B\psi)}_2^2\,\dd t
 \longrightarrow\frac{\norm{g}_2^2}{2}.
\end{equation}
Here the two inputs are orthogonal. Neither
$\mathcal G=\mathcal D$ nor $\mathcal D=\mathcal N$ has been established
for the retained PDE construction.

\begin{proposition}[Exact strong-terminal domain]\label{lem:term:domain}
Under \eqref{eq:term:limits}, the set of fixed inputs for which $F_\nu f$
converges strongly is exactly $\mathcal C\oplus\mathcal D$.
Its limit there is $B^*f$.
\end{proposition}
\begin{proof}
Write $f=c+n$ with $c\in\mathcal C$ and $n\in\mathcal N$.
The first summand has the strong limit $B^*c$ by
\eqref{eq:term:saturation}. Any strong limit of $F_\nu f$ must be its weak
limit $B^*c$. It exists precisely when $F_\nu n\to0$, namely when
$n\in\mathcal D$.
\end{proof}

For completeness, the positive contractions $K_\nu=F_\nu^*F_\nu$ make the
remaining question precise. Separability of $\HH$ gives weak-operator
cluster points, and each has the form
\begin{equation}\label{eq:term:residual}
 Q=P_{\mathcal C}+R,\qquad0\le R\le P_{\mathcal N}.
\end{equation}
Indeed, $K_\nu c\to c$ for $c\in\mathcal C$; self-adjointness removes the
off-diagonal blocks and positivity bounds the remaining block.
If $R$ ranges over the resulting cluster residuals, then
\begin{equation}\label{eq:term:kernelintersection}
 \mathcal D=\bigcap_R\ker(R|_{\mathcal N}).
\end{equation}
This follows from
$\ip{K_\nu n}{n}=\norm{F_\nu n}_2^2$ and positivity. If these norms did
not tend to zero while all limiting quadratic forms vanished, a subsequence
bounded away from zero would have a contradictory weak-operator cluster
point. Accordingly, $\mathcal D=\mathcal N$ is equivalent to global strong
convergence $F_\nu\to B^*$, and to weak or strong convergence
$K_\nu\to P_{\mathcal C}$. These are criteria, not a proof of completeness
for the drift.

\subsection{Physical reversal and the order of two blocks}

Suppose the positive-viscosity parabolic problem also exists for
$U^R(t,x)=-U(T-t,x)$. Its terminal propagator is
\begin{equation}\label{eq:term:physicaladjoint}
 R_\nu=F_\nu^*.
\end{equation}
The forward generator is $-A(t)+\nu\Delta$, whose Hilbert adjoint is
$A(t)+\nu\Delta$. Reversing chronological order therefore gives exactly
the generator associated with $U^R$. Equivalently, a forward solution paired
with a backward adjoint solution has constant inner product; smooth
approximation and the parabolic energy bounds pass the identity through
the endpoints. The diffusion coefficient retains its positive sign.

Equation \eqref{eq:term:limits} shows $R_\nu f\to Bf$ for each fixed input,
so the reversed block has zero limiting loss for every fixed $L^2$ datum.
It prepares conservative inputs and does not undo previously dissipated
energy. Its coefficient accumulation occurs at the initial endpoint, so
we do not apply the smooth-prefix assumption from time zero to this reversed
protocol.

Chronologically reversing first and then evolving forward gives
\begin{equation}\label{eq:term:reverseforward}
 F_\nu F_\nu^*f\longrightarrow f\qquad(f\in\HH),
\end{equation}
because the difference from $f$ is bounded by
$\norm{F_\nu^*f-Bf}_2+\norm{F_\nu Bf-f}_2$.
In the other chronological order,
\begin{equation}\label{eq:term:forwardreverse}
 F_\nu^*F_\nu(c+d)\longrightarrow c
 \qquad(c\in\mathcal C,\ d\in\mathcal D).
\end{equation}
For $c=B\psi$, use saturation and $F_\nu^*\psi\to B\psi$;
for $d$ use contractivity. This is an orthogonal filter on the resolved
space, with loss $\norm{d}_2^2/2$. It is not a global projection theorem.
Material reversal preserves the identity parcel map when the original block
has it. Scalar return for any fixed finite word follows from strong scalar
return for the block and its adjoint, since its limiting scalar map is the
identity and all factors are contractions.

\subsection{A counterexample to automatic completeness}

The extra requirement in \eqref{eq:term:kernelintersection} cannot be omitted.
On $\ell^2(\mathbb N_0\times\mathbb N_0)$, let
$Be_{j,r}=e_{j+1,r}$ and define finite-rank contractions
\[
 F_ne_{j,r}=\begin{cases}
 e_{j-1,r},&1\le j\le n,\ 0\le r<n,\\
 a_re_{n,r},&j=0,\ 0\le r<n,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad
 a_r=\begin{cases}0,&r\ \text{even},\\1/2,&r\ \text{odd}.\end{cases}
\]
The nonzero columns are orthogonal and have norm at most one.
On each fixed finitely supported vector, $F_n^*$ eventually agrees with $B$;
density gives strong adjoint convergence on the full space. Nevertheless,
$\norm{F_ne_{0,r}}=a_r$ for $n>r$. Thus $\mathcal D$ consists of the even
heads, while $\mathcal N$ consists of all heads, and
\[
 F_n^*F_n\longrightarrow P_{\mathcal C}
       +\tfrac14P_{\text{odd heads}}
 \quad\text{strongly}.
\]
This elementary operator example is not a PDE realization and does not prove
that the actual drift has a nonzero residual. It identifies the implication
that cannot be inferred solely from its terminal operator assumptions.

\subsection{One fixed periodic block and delayed loss}

Now suppose the chosen block has a nonzero $g\in\mathcal G$ with
$\norm{g}_2=1$, and repeat that identical block on each interval
$[(m-1)T,mT]$. The one-cycle map remains $F_\nu$, so the $m$-cycle map is
$F_\nu^m$. The drift is fixed independently of both the desired profile and
$\nu$; the initial datum encodes the profile. There is no compression of
infinitely many blocks into a finite time.

Since $B^*g=0$, the vectors $B^jg$ are orthonormal. More generally,
$B^j\mathcal G\perp B^k\mathcal G$ for $j\ne k$. This is the usual
wandering-subspace mechanism in the Wold theory of isometries
\cite{Sarkar2014}. On
$\HH_{\mathcal G}=\bigoplus_{j\ge0}B^j\mathcal G$,
\begin{equation}\label{eq:term:shift}
 F_\nu\Bigl(\sum_{j\ge0}B^jg_j\Bigr)
 \longrightarrow\sum_{j\ge1}B^{j-1}g_j,
 \qquad\sum_j\norm{g_j}_2^2<\infty.
\end{equation}
For a finite sum, the head disappears and every later summand lies in the
conservative range. Finite-sum approximation and contractivity prove the
series statement. The limiting backward shift preserves
$\HH_{\mathcal G}$, so telescoping proves convergence of every fixed power.
In particular $B^jg$ has zero limiting loss in its first $j$ cycles and
complete loss in cycle $j+1$. These delayed inputs are only asserted to lie
in $L^2$, even when $g$ is smooth.

Let $a_m\ge0$ and $\sum_{m\ge1}a_m<\infty$. Define
\begin{equation}\label{eq:term:profiledatum}
 f_a=\sum_{j\ge0}\sqrt{2a_{j+1}}\,B^jg.
\end{equation}
The series converges in $\HH$ and
$\norm{f_a}_2^2=2\sum_{m\ge1}a_m$. At each fixed $m\ge0$,
\begin{align}\label{eq:term:profiletails}
 F_\nu^mf_a&\longrightarrow f_m
   :=\sum_{j\ge m}\sqrt{2a_{j+1}}\,B^{j-m}g,\notag\\
 \tfrac12\norm{f_m}_2^2&=\sum_{r>m}a_r.
\end{align}
Consequently the physical energy loss in cycle $m\ge1$,
\begin{equation}\label{eq:term:bin}
 d_m^\nu(f)=\nu\int_{(m-1)T}^{mT}\norm{\nabla v_\nu(t;f)}_2^2\,\dd t
 =\tfrac12\bigl(\norm{F_\nu^{m-1}f}_2^2-\norm{F_\nu^mf}_2^2\bigr),
\end{equation}
satisfies $d_m^\nu(f_a)\to a_m$.

For this fixed datum the endpoint convergence is uniform over all cycle
numbers. Given $\varepsilon>0$, choose $M$ with
$\norm{(B^*)^Mf_a}_2<\varepsilon$. For $m\ge M$, contractivity gives
\[
 \norm{F_\nu^mf_a-(B^*)^mf_a}_2
 \le\norm{F_\nu^Mf_a-(B^*)^Mf_a}_2+2\varepsilon.
\]
The finitely many errors through $M$ tend to zero. Hence
\begin{equation}\label{eq:term:uniformcycles}
 \sup_{m\ge0}\norm{F_\nu^mf_a-(B^*)^mf_a}_2\longrightarrow0.
\end{equation}
This uses decay of the limiting shift on the prepared space. It supplies
neither operator-norm convergence nor uniform-in-cycle scalar return.

\subsection{Whole histograms, time measures and preparation stability}

For each fixed $\nu>0$, the mean-zero Poincare inequality and energy identity
give $\norm{v_\nu(t;f)}_2\le e^{-\nu t}\norm{f}_2$. Thus
\[
 \sum_{m\ge1}d_m^\nu(f_a)=\tfrac12\norm{f_a}_2^2
 =\sum_{m\ge1}a_m.
\]
Pointwise convergence of nonnegative bins and equality of these total masses
yield
\begin{equation}\label{eq:term:histogram}
 \sum_{m\ge1}|d_m^\nu(f_a)-a_m|\longrightarrow0.
\end{equation}
To see this directly, split at a fixed $M$. The finite head converges, and the
sum of both tail masses has limiting value $2\sum_{m>M}a_m$. Then let
$M\to\infty$. This closes the infinite-time tail without interchanging
an unbounded-time limit with $\nu\downarrow0$.

On each fixed smooth prefix of a cycle, the incoming endpoint converges
strongly by \eqref{eq:term:profiletails}; contractivity controls its difference
from the limiting input. Fixed-prefix inviscid convergence then preserves its
norm. There is therefore no limiting loss before the endpoint of that cycle.
Together with \eqref{eq:term:histogram}, this proves weak convergence of the
time-marginal measures
\begin{equation}\label{eq:term:timeatoms}
 \nu\norm{\nabla v_\nu(t;f_a)}_2^2\,\dd t
 \rightharpoonup\sum_{m\ge1}a_m\delta_{mT}
\end{equation}
against bounded continuous tests. Indeed, the mass after $MT$ is
$\norm{F_\nu^Mf_a}_2^2/2$ and tends to the target tail mass, giving tightness
at infinity. No spatial dissipation distribution is prescribed. When the
profile has positive mass, the viscous time measures are absolutely
continuous and their limit is atomic; total-variation convergence of these
unbinned measures is therefore false. Equation \eqref{eq:term:histogram}
concerns only cycle-binned energies.

Finally let $h,f\in\HH$ and use the same periodic drift. Linearity gives
solutions $w=v_\nu(h)-v_\nu(f)$ and $z=v_\nu(h)+v_\nu(f)$.
The energy identity and Cauchy--Schwarz imply
\begin{align}\label{eq:term:stability}
 \sum_{m\ge1}|d_m^\nu(h)-d_m^\nu(f)|
 &\le\nu\int_0^\infty
       |\ip{\nabla w}{\nabla z}|\,\dd t\notag\\
 &\le\tfrac12\norm{h-f}_2\norm{h+f}_2.
\end{align}
The bound is uniform in $\nu$ and covers the entire histogram. If $h$ is a
smooth mean-zero divergence-free approximation with
$\norm{h-f_a}_2\le\delta$, it follows that
\begin{equation}\label{eq:term:smoothapprox}
 \limsup_{\nu\downarrow0}\sum_{m\ge1}|d_m^\nu(h)-a_m|
 \le\delta\bigl(\norm{f_a}_2+\delta/2\bigr).
\end{equation}
Such approximations exist by Fourier truncation. This is a preparation-error
envelope, not exact smooth realization of the profile or a proof that every
individual bin limit exists for $h$. No effective cutoff for the retained
delayed states whose Fourier tails have not been quantitatively bounded is supplied.

\section{An explicit finite pressure-loop certificate}\label{app:finite}
This appendix states the retained analytic local bound and finite three-edge construction without appealing to an infinite cascade. The full control word is specified by finite formulas, but its enormous repetition count was not executed. The arithmetic checks and their scope are supplied separately.

\subsection{A holomorphic endpoint bound on the full space}
Let $V=Jp\,h(p\cdot x)$ and $W=Jq\,h(q\cdot x)$, where $p,q\in\Z^2\setminus\{0\}$ and $h$ is either sine or cosine. Put $\Lambda=|p|^2+|q|^2$ and $r=(100\Lambda)^{-1}$. The exact shear maps are $F_a(x)=x+aV(x)$ and $G_b(x)=x+bW(x)$. Let $H_\epsilon$ be the inviscid vector endpoint of \eqref{eq:rectangle}.

\begin{proposition}[Closed shear-loop endpoint]\label{prop:finite-endpoint}
For every integer carrier $k\ge1$, the exactly closed material-loop endpoint
extends holomorphically in its side parameter $z$, $|z|<r$, as a bounded
operator on the full complexified divergence-free $L^2$ space. Uniformly in
the carrier, $\norm{H_z}_{2\to2}<2$, its second-order coefficient is $K$, and
for real $0\le\epsilon\le r/2$,
\begin{equation}\label{eq:finite-local-pair}
\norm{H_\epsilon-I-\epsilon^2K}_{2\to2}\le4r^{-3}\epsilon^3,
\qquad
\norm{H_\epsilon-e^{\epsilon^2K}}_{2\to2}\le5r^{-3}\epsilon^3.
\end{equation}
The statement concerns closed endpoints; the individual open-segment
advection generators remain unbounded. We suppress the carrier in the notation.
\end{proposition}
\begin{proof}

First, $\norm{\mathbb P^{\perp}L_W\mathbb P}\le|q|^2$. Indeed, for a Fourier input at $\ell$ perpendicular to $\ell$, the output at $k=\ell+q\ne0$ satisfies
\[
|\mathbb P_k^{\perp} i(W_q\cdot\ell)\widehat f(\ell)|
=\frac{|W_q\cdot k|\,|q\cdot\widehat f(\ell)|}{|k|}
\le |W_q|\,|q|\,|\widehat f(\ell)|.
\]
At $k=0$ the gradient projection vanishes. Summing the two shear shifts gives the bound. Adjointness and \eqref{eq:curvature} yield
\begin{equation}\label{eq:finite-curvature-norm}
\norm K\le2|p|^2|q|^2.
\end{equation}

For $g=F_a\circ G_b$, set $M=(Dg)^{-T}$ and introduce the norm-one Riesz gradient $\mathcal R=\nabla(-\Delta)^{-1/2}$ from mean-zero scalars to vector fields. Then
\begin{equation}\label{eq:finite-projection}
\mathbb P_g^{\perp}=M\mathcal R[\mathcal R^*M^TM\mathcal R]^{-1}\mathcal R^*M^T,
\qquad \mathbb P_g=I-\mathbb P_g^{\perp}.
\end{equation}
For real parameters this is the orthogonal projection onto the transformed gradient space. For complex parameters use the transpose $M^T$, not its complex adjoint, to define the holomorphic extension. The fixed operator $\mathcal R^*$ does not vary.

Nilpotence of the shear derivatives gives
\[
M(a,b,x)=(I-aDV(G_bx)^T)(I-bDW(x)^T).
\]
For $|a|,|b|\le r$, the imaginary phase shift is at most $1/200$, and direct estimates give
\[
\norm{M-I}_\infty\le\frac{202}{19900}<\frac1{50}=:\delta.
\]
Writing $m=1+\delta$ and $b_0=1-2\delta-\delta^2=2399/2500$, a Neumann series in \eqref{eq:finite-projection} gives
\[
\norm{\mathbb P_g^{\perp}}\le\frac{m^2}{b_0}<\frac{11}{10},\quad
\norm{\mathbb P_g}<\frac{21}{10},\quad
\norm{\dot{\mathbb P^{\perp}}_g}\le5\norm{\dot M}.
\]
Along the four sides, whose common side length is the complex variable $z$ with $|z|\le r$, differentiation of the displayed formula for $M$ yields
\[
\int\norm{\dot M}\le\frac{20301}{995000}<\frac{21}{1000}.
\]
Consequently the bounded projection-transport equation has
\[
\int\norm{[\dot{\mathbb P}_g,\mathbb P_g]}\le\frac{441}{1000},
\qquad \norm{H_z}<2.
\]
This is a bound for an analytic family of closed endpoints, not for a bounded transport generator. Equality with the actual PDE endpoint follows first on smooth inputs by the moving-frame calculation and then on $L^2$ by density and unitarity. Carrier scaling replaces $M(a,b,x)$ by $M(a,b,kx)$ and leaves all these bounds unchanged. The fixed Riesz gradient in \eqref{eq:finite-projection} treats all Fourier modes, including off-carrier modes.

The sign of the second coefficient is fixed by
\[
(F_\epsilon)_*W=W-\epsilon[V,W]+O(\epsilon^2),
\qquad
H_\epsilon=e^{\epsilon\mathbb PL_W}e^{\epsilon\mathbb PL_V}
e^{-\epsilon\mathbb PL_{(F_\epsilon)_*W}}e^{-\epsilon\mathbb PL_V}.
\]
Expansion of the second jet on smooth inputs gives $H_0=I$, $H'_0=0$, and $H''_0/2=K$. Cauchy's bound for the analytic endpoint is $2r^{-n}$ on its degree-$n$ coefficient. Summing the tail for $0\le\epsilon\le r/2$ proves \eqref{eq:finite-local-pair}. The second estimate also uses \eqref{eq:finite-curvature-norm} and skew-adjointness.
\end{proof}
 Reversing and changing the sign of the inviscid control gives its inverse with the corresponding negative curvature; physical diffusion remains positive.

\subsection{Three exact protected rotations}
In chronological order use $(1,0)\to(2,0)$ with $(1,1)$ fixed, then $(1,1)\to(2,1)$ with $(2,0)$ fixed, and finally $(2,1)\to(2,2)$ with $(2,0)$ fixed. Rotate coordinates by $R^{-1}(x,y)=(y,-x)$ for the last step, so its interpolation target is $(1,-2)\to(2,-2)$. In each row below, $L_s=\sum_jc_{s,j}B_j$ in the appropriate coordinates.
\begin{center}
\begin{tabular}{crrr}
\toprule
$j$ & $c_{1,j}$ & $c_{2,j}$ & $c_{3,j}$\\
\midrule
1 & $1482247/33246$ & $56577930435/4337011904$ & $-11201047/55339962$\\
2 & $-309179/7388$ & $-221789963395/13011035712$ & $65839657/73786616$\\
3 & $3024385/99738$ & $451541912575/19516553568$ & $-883910053/830099430$\\
4 & $-2571335/265968$ & $-315546954775/17348047616$ & $183136421/442719696$\\
5 & $0$ & $75243486565/13011035712$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
These coefficients set the unnormalized forward speed to one and every other incident edge to zero. The normalized speeds satisfy $a_s^2=4,5/2,8/5$, respectively. Hence the rotation times are $\tau_s=\pi/(2a_s)<2$. The distinction between normalized and unnormalized modes is necessary for these times.

\subsection{A completely specified repetition rule}
For one step, suppress the subscript $s$ and define
\begin{align*}
\Lambda_j&=2j^2+1,&r_j&=(100\Lambda_j)^{-1},&z_j&=\lceil\sqrt{|c_j|}\rceil,\\
A&=10\sum_jr_j^{-3}|c_j|z_j,&
S&=4\sum_j|c_j|j^2(j^2+1),&
D&=\sum_jz_j\Lambda_j\lceil\sqrt{\Lambda_j}\rceil.
\end{align*}
The letter $D$ here is a finite budget constant, unrelated to the loss space $\mathcal D$. At step parameter $h$, omit zero coefficients and process the remaining indices in increasing order. For each $j$, use a cosine primitive with orientation $\operatorname{sign}(c_j)$ and a sine primitive with orientation $-\operatorname{sign}(c_j)$, both of side $\sqrt{|c_j|h}$. Negative orientation means the reversed, sign-changed four-segment real word, still run for positive physical time. Denote the actual supercycle by $S_h$. When $h|c_j|\le r_j^2/4$, unitary telescoping and a bounded-operator splitting estimate give
\[
\norm{S_h-e^{hL}}\le Ah^{3/2}+\tfrac12 S^2h^2.
\]
After $N$ repetitions with $h=\tau/N$ the error is at most
\[
\frac{A\tau^{3/2}}{\sqrt N}+\frac{S^2\tau^2}{2N}.
\]
For $\eta_s=\eta/3$, choose
\begin{equation}\label{eq:finite-N}
N_s=\max\left\{
\left\lceil\frac{32A_s^2}{\eta_s^2}\right\rceil,
\left\lceil\frac{4S_s^2}{\eta_s}\right\rceil,
\left\lceil8\max_j|c_{s,j}|r_j^{-2}\right\rceil,
32768D_s^2,1\right\}.
\end{equation}
The first two terms make each error contribution at most $\eta_s/2$, the third enforces the side restriction, and the fourth controls partial-supercycle Sobolev growth. The three steps give inviscid core error at most $\eta$.

At $\eta=1/100$ the integers are
\begin{align*}
N_1&=2355128398245974999441644851796493,\\
N_2&=11895154257967525217800539311007071,\\
N_3&=261433739490513830113953620312.
\end{align*}
There are $8,10,8$ primitive loops per supercycle, respectively, for a total
\[
8N_1+10N_2+8N_3=137794661235558976284179463553405150.
\]

These formulas specify a finite word. The word was not executed, discretized, or simulated; the rational arithmetic and complete-support Fourier identities were checked. This is a conservative sufficient cost and gives no lower bound on the best possible cost.

\begin{figure}[htbp]
\centering\includegraphics[width=0.65\textwidth]{finite_loop_cost.pdf}
\caption{Primitive-loop counts in the three retained sufficient transfer steps at $\eta=1/100$, obtained by multiplying the displayed repetition counts by $8,10,8$. The total is approximately $1.378\times10^{35}$. These are conservative sufficient analytic costs of an unexecuted word; they are neither measured runtimes nor lower bounds on the cost of a better construction.}\label{fig:loop-cost}
\end{figure}

\subsection{Positive-viscosity and scalar estimates}
For the exact scaled norm $\norm f_{H^2_k}^2=\norm f_2^2+2k^{-2}\norm{\nabla f}_2^2+k^{-4}\norm{\nabla^2f}_2^2$, the differentiated energy estimate is
\[
\frac{\mathrm d}{\mathrm dt}\norm v_{H^2_k}
\le4\bigl(\norm{DU}_\infty+k^{-1}\norm{D^2U}_\infty\bigr)\norm v_{H^2_k}.
\]
Each primitive at side $\epsilon\le r/2$ has growth at most $\exp(64\Lambda^{3/2}\epsilon)$. This follows from $\norm{DU}\le2\Lambda$ and $\norm{D^2U}\le2\Lambda^{3/2}$ for every constituent field, including the pushed-forward shear. Thus one supercycle has growth at most $\exp(128D\sqrt h)\le e<3$ under \eqref{eq:finite-N}. This estimates one short supercycle, not the entire repeated prefix.

Ideal states stay in the protected block, whose maximal squared frequency is $8k^2$. They therefore have $H^2_k$ norm at most $9$ times their $L^2$ norm. If a supercycle occupies physical duration $d$, Duhamel's formula on an ideal input $g$ gives
\[
\norm{(S_{\nu,d}-S_{0,d})g}_2
\le\nu\int_0^d\norm{\Delta v_0(t;g)}_2\dd t
\le27\nu k^2d\norm g_2.
\]
Telescope actual viscous factors against ideal unitary factors. In each local difference the right prefix is ideal, while the left actual suffix is contractive. Summing durations gives \eqref{eq:finite-pump}, without a Sobolev bound growing exponentially in the total loop count. Flat nonnegative time pulses can assign the finite segments any total duration $T_0$ while preserving their action and these integrated bounds.

An inviscid scalar supercycle is exactly the identity. The same argument, now with the fixed scalar input at each ideal endpoint and growth bound $3$, gives \eqref{eq:finite-scalar}. At $\eta=1/100$ and $\nu k^2T_0\le1/2700$, the vector norm error is at most $1/50$; at least $(49/50)^2$ of the initial energy lies in the target core. This is an analytic sufficient bound, not an observed transfer efficiency.

Finally, the low-frequency/path estimate in Appendix~\ref{app:terminal}, applied after this prefix with radius $2\sqrt2\,k$, gives \eqref{eq:tail-obstruction}. Under $P_{\rm tail}\le1/(8k)$, use $2\sqrt2<3$ to obtain the norm ratio $123/200$ and retained energy ratio $15129/40000$. The argument applies only to the stated continuation class and budget; it does not evaluate the actual infinite tail constructed earlier.

\section{Scope of the retained formal verification}\label{app:formal}

The supplied Lean~4~\cite{Lean2021} and mathlib~\cite{Mathlib2020} evidence verifies two kinds of statements: conditional
Hilbert-space consequences of specified terminal-operator hypotheses, and
finite Fourier, differential and material-flow identities for the actual
shear controls. The accepted packet contains sixteen modules. Its preserved
30 October 2026 cold-build receipt reports a successful build of all sixteen
with zero case reuse and 171 ordinary axiom audits, using only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The toolchain is Lean~4.35.0-rc4 with the supplied pinned mathlib manifest.
We checked the source hashes against the accepted receipt during manuscript
preparation; no new compiler execution or formal extension is claimed.

Five modules prove the convergent Hilbert series defining the prepared
profile, its exact half-squared-norm losses, the conservative channel,
the maximal single-cycle strong-limit domain $\mathcal C\oplus\mathcal D$,
the two ordered operator echoes, fixed-cycle and uniform-in-cycle convergence
for each fixed prepared datum, and the full $\ell^1$ histogram limit. The
last conclusion retains an explicit positive-parameter complete-decay
hypothesis. The all-bin preparation bound is proved for arbitrary
contractions. Contractivity, the strong adjoint limit to an isometry, and a
unit vector in the \emph{actual} dissipative space $\mathcal D$ are inputs.
The formal statements do not substitute membership in $\ker B^*$ for
complete dissipation.

Nine modules establish the literal finite-polynomial Fourier calculation
on the full integer lattice, the adjacent-edge law, the four-basis
collinear block with exactly zero exterior coefficients, and its
interpretation as ordinary derivatives, projected advection and a periodic
pressure gradient. They retain the original normalization, including the
factor of two between the physical generator and a historical diagnostic
checker. ``Full lattice'' here means that coefficient identities hold at
every output frequency; it does not mean that an infinite-dimensional
$L^2$ operator closure or a loop approximation theorem has been formalized.
The non-collinear protected prefix and its analytic error estimates are
outside this accepted packet.

Two further modules establish the explicit real-plane shear flows, their
coordinate derivatives, the divergence-free pushed field, and exact
chronological closure of the four-segment material loop and its signed
finite concatenations. The integer-frequency flows are proved equivariant
under $2\pi\Z^2$ translations. These are torus-compatible planar lifts;
the formal development does not construct a quotient-torus flow object.
The return of an arbitrary material label follows kinematically from the
endpoint identity and is not a formal theorem about the scalar diffusion
PDE.

The actual PDE propagators and their energy and adjoint identities, the
finite-path derivation of the terminal isometry, the nonzero dissipative
PDE head, the pressure-loop remainder, the infinite cascade and its
regularity, scalar return through accumulation, and physical-time
convergence of dissipation measures remain analytic arguments. Exact
smooth delayed inputs and terminal completeness remain unresolved.
The broader Wold resolved-space description, residual-cluster
classification and abstract counterexample are also analytic source
results, rather than theorems of this packet. The supplied independent AI
joined source-fidelity review accepted the bounded formal interface; it
did not certify the entire analytic construction. The supporting scope map
identifies the exact declarations and retained evidence for each claim.

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}